\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{patchplots}
\usetikzlibrary{arrows.meta}
\usepackage{placeins}
\definecolor{traceblue}{RGB}{24,88,145}
\definecolor{traceorange}{RGB}{178,86,20}
\definecolor{zerogray}{RGB}{105,105,105}
\tikzset{proofedge/.style={line width=.9pt},
  traceA/.style={traceblue,line width=1.2pt},
  traceB/.style={traceorange,line width=1.2pt},
  guide/.style={densely dashed,line width=.6pt},
  proofdot/.style={circle,fill=black,inner sep=1.5pt}}

\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Pq}{\mathcal P_q}
\newcommand{\Pm}{\mathcal P_{mq}}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\inte}{\operatorname{int}}
\DeclareMathOperator{\spanop}{span}
\title{Equivariant Perturbation in Gomory and Johnson's\\
Infinite Group Problem. IV.\\The General Unimodular Two-Dimensional Case}
\author{Robert Hildebrand\thanks{Grado Department of Industrial and Systems Engineering,
Virginia Tech. Email: \texttt{rhil@vt.edu}.}
\and Matthias K\"oppe\thanks{Department of Mathematics, University of California,
Davis. Email: \texttt{mkoeppe@math.ucdavis.edu}.}
\and Luze Xu\thanks{Department of Mathematics, Hong Kong University of Science
and Technology. Email: \texttt{xuluze@ust.hk}.}}
\date{Alternative proof and Lean formalization\\December 13, 2026}
\hypersetup{pdfauthor={Robert Hildebrand, Matthias Köppe and Luze Xu},
 pdftitle={Equivariant Perturbation in Gomory and Johnson's Infinite Group Problem. IV. The General Unimodular Two-Dimensional Case},
 pdfkeywords={infinite group problem, cutting planes, extremality, facets, finite witnesses}}
\begin{document}
\maketitle
\begin{abstract}
We characterize extremality and facetness of continuous piecewise linear
minimal valid functions for the two-row infinite group problem on the
standard unimodular triangulation. For every integer $m\ge3$, such a
function is a facet if and only if it is extreme, and these conditions
hold if and only if its restriction to the grid $(mq)^{-1}\mathbb Z^2$
is extreme for the finite group problem. This removes the diagonal
constrainedness assumption from the earlier two-dimensional result.
The structural result applies more generally to continuous periodic
solutions of any finite family of valid coarse face equations that vanish
at the coarse vertices: every nonzero solution space contains a nonzero
piecewise linear solution on each refinement with $m\ge3$.
A free triangle interior supports a refined-grid tent. When no such interior remains, the proof reconstructs triangle functions from their boundary traces.
The remaining functional equations involve only an edge parameter and
its reflection, and are controlled by one finite matrix. We also give
an overlapping-separability lemma and an elementary finite-sampling
result for reflection equations. The characterization yields an exact
finite linear-algebra test for extremality and facetness.
\end{abstract}

\section{Introduction}\label{sec:introduction}

This paper gives an alternative proof of the main characterization in
our earlier preprint~\cite{hkx}. We give a finite-witness argument and
describe its formalization in Lean.

Gomory and Johnson's infinite group problem provides a framework for
studying cutting planes through functions whose values are coefficients
of valid inequalities~\cite{gj1,gj2}. Minimality expresses the absence of
pointwise domination by a stronger valid function; extremality and
facetness impose stronger irreducibility requirements. Even a continuous
piecewise linear function with a finite description must be compared
with an infinite-dimensional class of valid functions. A finite test for
these properties is therefore a substantive result, rather than an
immediate consequence of piecewise linearity.

The one-row theory relates extremality to finite restrictions and
constructs perturbations using translations and reflections~\cite{bhk1,survey2}.
For two rows, Basu, Hildebrand, and K\"oppe developed the necessary
geometric and functional-equation tools and proved a finite-restriction
characterization for diagonally constrained functions~\cite{bhk3}.
The general case permits additional interactions among horizontal,
vertical, and diagonal edges and triangle interiors. We treat all of
these interactions on the standard triangulation, without a diagonal
constrainedness assumption.

Our central structural theorem concerns face equations independently of
the group problem: a nonzero continuous solution space with zero coarse
vertex values always contains a piecewise linear witness on the refined
grid. Applying this result to the tight additivities of a minimal valid
function yields the extremality--facetness characterization.
The proof separates the geometry from the final linear algebra. The
ordinary interval lemma first identifies pieces that must be affine.
Other triangle functions are signed copies of one another or are sums
of boundary functions. Eliminating these interiors leaves equations
between edge traces at $t$ and $1-t$. Their coefficients do not depend
on $t$, so the two sampled vectors can be realized at the reflected grid parameters
$1/m$ and $1-1/m$, with at least one vector nonzero. This produces the finite perturbation needed for the main
characterization. The procedure is a proof of existence; the resulting
extremality test can be implemented directly on the finite group without
performing the geometric elimination.

Related one-row work describes perturbation spaces through partial
symmetries and decomposition theorems~\cite{hkoz}; computational tools
for that setting are developed in~\cite{software}. Here the only residual
symmetry needed is reflection of an interval. We give its elementary
matrix formulation directly. For broader background on the infinite
group relaxation, see~\cite{survey1,survey2}.

\subsection{The functions and their triangulation}\label{sec:mesh-intro}
Write $\R$ and $\Z$ for the real numbers and integers, and let
$e_1=(1,0)$ and $e_2=(0,1)$. For a positive integer $q$, the grid
\[
 G_q=q^{-1}\Z^2=\{(i/q,j/q):i,j\in\Z\}
\]
has spacing $1/q$. Draw the horizontal and vertical grid lines and split
every grid square by its descending diagonal. The resulting triangulation
is denoted by $\mathcal P_q$; Figure~\ref{fig:triangulation} shows a patch.
Equivalently, its two-dimensional cells are
\[
 v+q^{-1}\operatorname{conv}\{0,e_1,e_2\},\qquad
 v-q^{-1}\operatorname{conv}\{0,e_1,e_2\},\qquad v\in G_q,
\]
where $\operatorname{conv}$ denotes convex hull. The triangulation includes
these closed triangles, their closed edges, and their vertices; all are
called \emph{faces}. Its edges are parallel to $e_1$, $e_2$, or $e_1-e_2$.

A function $\pi:\R^2\to\R$ is \emph{continuous piecewise linear over
$\mathcal P_q$} if, on each triangle $K$, it has a formula
\[
 \pi(x)=g_K\cdot x+c_K\qquad(x\in K),
\]
with $g_K\in\R^2$, $c_K\in\R$, and the formulas agree on shared edges.
Here $g_K\cdot x$ is the Euclidean dot product, and $g_K$ is the
\emph{gradient} (or \emph{slope}) on $K$. As customary in this subject,
``piecewise linear'' allows a constant term on each piece: the pieces
are affine. There is no requirement that neighboring triangles have
different gradients.

Equivalently, assign a height to each vertex of $G_q$ and interpolate
with a planar surface over each triangle. If $K$ has vertices $v_0,v_1,v_2$,
then for $s,t\ge0$ with $s+t\le1$,
\[
 \pi((1-s-t)v_0+sv_1+tv_2)
 =(1-s-t)\pi(v_0)+s\pi(v_1)+t\pi(v_2).
\]
For example, heights $0,1/3,2/3$ at $0,e_1/4,e_2/4$ give
$\pi(x)=\frac43x_1+\frac83x_2$ on that triangle. This is one piece
of the blue surface in Figure~\ref{fig:genuine-examples}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.8cm,y=1.8cm,font=\small]
\fill[traceblue!12] (0,0)--(1,0)--(0,1)--cycle;
\draw[step=1,gray!65] (0,0) grid (2,2);
\draw[gray!65] (0,1)--(1,0) (0,2)--(2,0) (1,2)--(2,1);
\draw[traceA] (0,0)--(1,0)--(0,1)--cycle;
\foreach \x in {0,1,2}{\foreach \y in {0,1,2}{
 \fill (\x,\y) circle (1.1pt);
}}
\node[below left] at (0,0) {$0$};
\node[below] at (1,0) {$1/q$};
\node[left] at (0,1) {$1/q$};
\node[below] at (2,0) {$2/q$};
\node[left] at (0,2) {$2/q$};
\node[align=left,anchor=west,text width=6.8cm] at (2.45,1.15)
 {Three edge directions:\\[3pt]
  $e_1,\quad e_2,\quad e_1-e_2$.\\[8pt]
  Each triangle is an affine copy of\\
  $T=\{(s,t):s,t\ge0,\ s+t\le1\}$.};
\end{tikzpicture}
\caption{The standard triangulation $\Pq$. The shaded elementary triangle
has vertices $0,e_1/q,e_2/q$. The proof uses its three edge directions,
the unimodularity of each pair of nonparallel directions, and the
refinements obtained by replacing $q$ with $mq$.}
\label{fig:triangulation}
\end{figure}

We study functions periodic modulo $\Z^2$, meaning
$\pi(x+z)=\pi(x)$ for every $z\in\Z^2$. Their surfaces repeat over
integer translates of the unit square. Thus a periodic function over
$\mathcal P_q$ is specified by $q^2$ vertex heights, with opposite
boundaries identified. For a positive integer $m$, replacing $q$ by $mq$
gives the finer grid $G_{mq}$ and triangulation $\mathcal P_{mq}$.
Each coarse triangle is a union of refined triangles.

\subsection{Two examples to keep in mind}
Figure~\ref{fig:genuine-examples} shows two periodic surfaces over
$\mathcal P_4$. Both depend on both coordinates. They are minimal valid
functions for $\mathbf f=(1/4,1/4)$, but only the blue one is extreme.
The orange surface is the average of two different valid surfaces.
Their exact formulas and proofs are in Section~\ref{sec:genuine-examples}.
In the group problem, ``valid'' means that the function supplies the
coefficients of a valid inequality; ``minimal'' means that no coefficient
can be decreased without losing validity. ``Extreme'' means that the
function is not the midpoint of two distinct valid functions.
These definitions are made precise in Section~\ref{sec:group}.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.48\textwidth}\centering
\textbf{Extreme: $\eta_E$}\par\smallskip
\begin{tikzpicture}
\begin{axis}[width=\linewidth,height=6.1cm,view={35}{30},
 xmin=0,xmax=1,ymin=0,ymax=1,zmin=0,zmax=1,
 xlabel={$x_1$},ylabel={$x_2$},zlabel={value},
 xtick={0,.5,1},ytick={0,.5,1},ztick={0,.5,1},
 tick label style={font=\scriptsize},label style={font=\small},
colormap={genuineE}{color(0cm)=(traceblue!12);color(1cm)=(traceblue)},grid=major]
\addplot3[patch,patch type=triangle,shader=flat,draw=traceblue!65] coordinates {
(0.00,0.00,0.0000000000) (0.25,0.00,0.3333333333) (0.00,0.25,0.6666666667)
(0.25,0.25,1.0000000000) (0.00,0.25,0.6666666667) (0.25,0.00,0.3333333333)
(0.00,0.25,0.6666666667) (0.25,0.25,1.0000000000) (0.00,0.50,0.0000000000)
(0.25,0.50,0.3333333333) (0.00,0.50,0.0000000000) (0.25,0.25,1.0000000000)
(0.00,0.50,0.0000000000) (0.25,0.50,0.3333333333) (0.00,0.75,0.6666666667)
(0.25,0.75,1.0000000000) (0.00,0.75,0.6666666667) (0.25,0.50,0.3333333333)
(0.00,0.75,0.6666666667) (0.25,0.75,1.0000000000) (0.00,1.00,0.0000000000)
(0.25,1.00,0.3333333333) (0.00,1.00,0.0000000000) (0.25,0.75,1.0000000000)
(0.25,0.00,0.3333333333) (0.50,0.00,0.6666666667) (0.25,0.25,1.0000000000)
(0.50,0.25,0.0000000000) (0.25,0.25,1.0000000000) (0.50,0.00,0.6666666667)
(0.25,0.25,1.0000000000) (0.50,0.25,0.0000000000) (0.25,0.50,0.3333333333)
(0.50,0.50,0.6666666667) (0.25,0.50,0.3333333333) (0.50,0.25,0.0000000000)
(0.25,0.50,0.3333333333) (0.50,0.50,0.6666666667) (0.25,0.75,1.0000000000)
(0.50,0.75,0.0000000000) (0.25,0.75,1.0000000000) (0.50,0.50,0.6666666667)
(0.25,0.75,1.0000000000) (0.50,0.75,0.0000000000) (0.25,1.00,0.3333333333)
(0.50,1.00,0.6666666667) (0.25,1.00,0.3333333333) (0.50,0.75,0.0000000000)
(0.50,0.00,0.6666666667) (0.75,0.00,1.0000000000) (0.50,0.25,0.0000000000)
(0.75,0.25,0.3333333333) (0.50,0.25,0.0000000000) (0.75,0.00,1.0000000000)
(0.50,0.25,0.0000000000) (0.75,0.25,0.3333333333) (0.50,0.50,0.6666666667)
(0.75,0.50,1.0000000000) (0.50,0.50,0.6666666667) (0.75,0.25,0.3333333333)
(0.50,0.50,0.6666666667) (0.75,0.50,1.0000000000) (0.50,0.75,0.0000000000)
(0.75,0.75,0.3333333333) (0.50,0.75,0.0000000000) (0.75,0.50,1.0000000000)
(0.50,0.75,0.0000000000) (0.75,0.75,0.3333333333) (0.50,1.00,0.6666666667)
(0.75,1.00,1.0000000000) (0.50,1.00,0.6666666667) (0.75,0.75,0.3333333333)
(0.75,0.00,1.0000000000) (1.00,0.00,0.0000000000) (0.75,0.25,0.3333333333)
(1.00,0.25,0.6666666667) (0.75,0.25,0.3333333333) (1.00,0.00,0.0000000000)
(0.75,0.25,0.3333333333) (1.00,0.25,0.6666666667) (0.75,0.50,1.0000000000)
(1.00,0.50,0.0000000000) (0.75,0.50,1.0000000000) (1.00,0.25,0.6666666667)
(0.75,0.50,1.0000000000) (1.00,0.50,0.0000000000) (0.75,0.75,0.3333333333)
(1.00,0.75,0.6666666667) (0.75,0.75,0.3333333333) (1.00,0.50,0.0000000000)
(0.75,0.75,0.3333333333) (1.00,0.75,0.6666666667) (0.75,1.00,1.0000000000)
(1.00,1.00,0.0000000000) (0.75,1.00,1.0000000000) (1.00,0.75,0.6666666667)
};
\end{axis}
\end{tikzpicture}
\end{minipage}
\hfill
\begin{minipage}[t]{.48\textwidth}\centering
\textbf{Minimal, not extreme: $\eta_N$}\par\smallskip
\begin{tikzpicture}
\begin{axis}[width=\linewidth,height=6.1cm,view={35}{30},
 xmin=0,xmax=1,ymin=0,ymax=1,zmin=0,zmax=1,
 xlabel={$x_1$},ylabel={$x_2$},zlabel={value},
 xtick={0,.5,1},ytick={0,.5,1},ztick={0,.5,1},
 tick label style={font=\scriptsize},label style={font=\small},
colormap={genuineN}{color(0cm)=(traceorange!12);color(1cm)=(traceorange)},grid=major]
\addplot3[patch,patch type=triangle,shader=flat,draw=traceorange!65] coordinates {
(0.00,0.00,0.0000000000) (0.25,0.00,0.5000000000) (0.00,0.25,0.5000000000)
(0.25,0.25,1.0000000000) (0.00,0.25,0.5000000000) (0.25,0.00,0.5000000000)
(0.00,0.25,0.5000000000) (0.25,0.25,1.0000000000) (0.00,0.50,0.3333333333)
(0.25,0.50,0.8333333333) (0.00,0.50,0.3333333333) (0.25,0.25,1.0000000000)
(0.00,0.50,0.3333333333) (0.25,0.50,0.8333333333) (0.00,0.75,0.1666666667)
(0.25,0.75,0.6666666667) (0.00,0.75,0.1666666667) (0.25,0.50,0.8333333333)
(0.00,0.75,0.1666666667) (0.25,0.75,0.6666666667) (0.00,1.00,0.0000000000)
(0.25,1.00,0.5000000000) (0.00,1.00,0.0000000000) (0.25,0.75,0.6666666667)
(0.25,0.00,0.5000000000) (0.50,0.00,0.3333333333) (0.25,0.25,1.0000000000)
(0.50,0.25,0.8333333333) (0.25,0.25,1.0000000000) (0.50,0.00,0.3333333333)
(0.25,0.25,1.0000000000) (0.50,0.25,0.8333333333) (0.25,0.50,0.8333333333)
(0.50,0.50,0.6666666667) (0.25,0.50,0.8333333333) (0.50,0.25,0.8333333333)
(0.25,0.50,0.8333333333) (0.50,0.50,0.6666666667) (0.25,0.75,0.6666666667)
(0.50,0.75,0.5000000000) (0.25,0.75,0.6666666667) (0.50,0.50,0.6666666667)
(0.25,0.75,0.6666666667) (0.50,0.75,0.5000000000) (0.25,1.00,0.5000000000)
(0.50,1.00,0.3333333333) (0.25,1.00,0.5000000000) (0.50,0.75,0.5000000000)
(0.50,0.00,0.3333333333) (0.75,0.00,0.1666666667) (0.50,0.25,0.8333333333)
(0.75,0.25,0.6666666667) (0.50,0.25,0.8333333333) (0.75,0.00,0.1666666667)
(0.50,0.25,0.8333333333) (0.75,0.25,0.6666666667) (0.50,0.50,0.6666666667)
(0.75,0.50,0.5000000000) (0.50,0.50,0.6666666667) (0.75,0.25,0.6666666667)
(0.50,0.50,0.6666666667) (0.75,0.50,0.5000000000) (0.50,0.75,0.5000000000)
(0.75,0.75,0.3333333333) (0.50,0.75,0.5000000000) (0.75,0.50,0.5000000000)
(0.50,0.75,0.5000000000) (0.75,0.75,0.3333333333) (0.50,1.00,0.3333333333)
(0.75,1.00,0.1666666667) (0.50,1.00,0.3333333333) (0.75,0.75,0.3333333333)
(0.75,0.00,0.1666666667) (1.00,0.00,0.0000000000) (0.75,0.25,0.6666666667)
(1.00,0.25,0.5000000000) (0.75,0.25,0.6666666667) (1.00,0.00,0.0000000000)
(0.75,0.25,0.6666666667) (1.00,0.25,0.5000000000) (0.75,0.50,0.5000000000)
(1.00,0.50,0.3333333333) (0.75,0.50,0.5000000000) (1.00,0.25,0.5000000000)
(0.75,0.50,0.5000000000) (1.00,0.50,0.3333333333) (0.75,0.75,0.3333333333)
(1.00,0.75,0.1666666667) (0.75,0.75,0.3333333333) (1.00,0.50,0.3333333333)
(0.75,0.75,0.3333333333) (1.00,0.75,0.1666666667) (0.75,1.00,0.1666666667)
(1.00,1.00,0.0000000000) (0.75,1.00,0.1666666667) (1.00,0.75,0.1666666667)
};
\end{axis}
\end{tikzpicture}
\end{minipage}
\caption{Genuinely two-dimensional examples for $\mathbf f=(1/4,1/4)$,
shown over $[0,1]^2$ with the triangles of $\mathcal P_4$ drawn explicitly.
Left: $\eta_E$ has three gradients and is extreme by the three-slope
 theorem. Right: $\eta_N$ is the nontrivial average of $g(x_1)$ and
$g(x_2)$ and is therefore not extreme. Both have nonparallel gradients,
so neither is constant along a fixed direction in the plane.}
\label{fig:genuine-examples}
\end{figure}
\FloatBarrier

\subsection{The main result}
Fix a vector $\mathbf f\in G_q\setminus\Z^2$, the prescribed group sum
modulo $\Z^2$. The notation $R_{\mathbf f}(G,\Z^2)$ denotes the group
problem on the set of arguments $G$; its formal definition and the
meaning of a facet are given in Section~\ref{sec:group}.
For a minimal valid function $\pi$, write
\[
E(\pi)=\{(x,y):\pi(x)+\pi(y)=\pi(x+y)\}.
\]
Minimal valid functions are periodic modulo $\Z^2$, and we impose the
same periodicity on their perturbations. Coarse faces and sampling-grid
points consequently have finitely many representatives modulo $\Z^2$.
For a function $u$, $u|_S$ denotes its restriction to $S$;
$u|_S=0$ means that it vanishes at every point of $S$.

\begin{theorem}\label{thm:main}
Fix $q\in\Z_{>0}$ and $\mathbf f\in G_q\setminus\Z^2$. Let $\pi$ be a continuous piecewise linear minimal valid function for
$R_{\mathbf f}(\R^2,\Z^2)$ over $\Pq$, and let $m\ge3$ be an integer.
The following are equivalent:
\begin{enumerate}
\item $\pi$ is a facet for $R_{\mathbf f}(\R^2,\Z^2)$;
\item $\pi$ is extreme for $R_{\mathbf f}(\R^2,\Z^2)$;
\item $\pi|_{G_{mq}}$ is extreme for
      $R_{\mathbf f}(G_{mq},\Z^2)$.
\end{enumerate}
\end{theorem}

\subsection*{The idea of the proof}
The difficult implication is finite extremality $\Rightarrow$ facetness.
A distinct minimal facet competitor would give a nonzero continuous
additivity solution that vanishes on the sampling grid. The finite-witness
theorem produces a \emph{new} solution with a nonzero grid value,
contradicting finite extremality.

The construction has two cases. After identifying signed copies of
triangles, the geometric reduction either leaves a free triangle interior
or determines every remaining interior from boundary traces. A free
interior supports a tent at a refined-grid vertex. In the other case,
the edge traces satisfy
\[
 Af(t)+Bf(1-t)=0.
\]
The associated \emph{edge-relation matrix}
$M=\left(\begin{smallmatrix}A&B\\B&A\end{smallmatrix}\right)$ is independent
of $t$. Its kernel supplies a solution with a nonzero value at $1/m$ or
$1-1/m$, and reconstruction preserves that value.
Proposition~\ref{prop:reconstruct} establishes the reduction and its
boundary compatibility. The separate \emph{finite tight-additivity matrix}
$C_\pi$ in Section~\ref{sec:algorithm} implements the extremality test;
constructing $M$ is needed only for the proof.

Figure~\ref{fig:proof-roadmap} summarizes the dependencies of the proof.

\begin{figure}[p]
\centering
\begin{tikzpicture}[
 box/.style={draw=traceblue!65,fill=traceblue!5,rounded corners=2pt,
  align=center,text width=3.55cm,minimum height=1.35cm,inner sep=5pt,
  font=\footnotesize},
 core/.style={box,draw=traceorange,fill=traceorange!8},
 arrow/.style={-{Stealth[length=2mm]},thick,draw=traceblue!80},
 note/.style={font=\scriptsize,align=center,fill=white,inner sep=2pt}]
\node[box] (geometry) at (-4.4,0)
 {\textbf{Finite face geometry}\\
 Lemmas~\ref{lem:projections}--\ref{lem:types}\\
 projections, additivity, face types};
\node[box] (local) at (0,0)
 {\textbf{Local functional equations}\\
 Theorem~\ref{thm:interval};
 Lemmas~\ref{lem:two},
 \ref{lem:canonical}, \ref{lem:direction}};
\node[box] (finite) at (4.4,0)
 {\textbf{Finite extremality}\\
 Lemma~\ref{lem:finite}\\
 tight equations have zero kernel};
\node[core] (reconstruct) at (-2.2,-2.4)
 {\textbf{Geometric reduction}\\
 Proposition~\ref{prop:reconstruct}\\
 edge equations and free interiors};
\node[box] (matrix) at (2.2,-2.4)
 {\textbf{One fixed matrix}\\
 Lemma~\ref{lem:matrix}\\
 edge freedom can be sampled};
\node[core] (visible) at (-2.2,-4.8)
 {\textbf{Finite witnesses}\\
 Theorem~\ref{thm:finite-witness}\\
 $W_\Sigma\ne0\Rightarrow\exists v\in W_\Sigma$\\
 with $v|_{G_{mq}}\ne0$};
\node[box] (competitor) at (2.2,-4.8)
 {\textbf{A facet competitor}\\
 Lemmas~\ref{lem:regularity}, \ref{lem:finite}\\
 $u=\pi'-\pi\in W_{\Sigma_\pi}$ and\\ $u|_{G_{mq}}=0$};
\node[core,text width=6cm] (contradiction) at (0,-7.2)
 {\textbf{Contradiction unless $u=0$}\\
 A nonzero $u$ yields a visible $v$, but finite extremality
 forces every such $v$ to vanish on $G_{mq}$.\\
 Theorem~\ref{thm:facet-criterion}: finite extreme $\Rightarrow$ facet.};
\node[box,text width=6cm] (main) at (0,-9.8)
 {\textbf{Main theorem (Theorem~\ref{thm:main})}\\
 facet $\Longleftrightarrow$ extreme
 $\Longleftrightarrow$ finite extreme\\[2pt]
 Remaining arrows: facet $\Rightarrow$ extreme;\\
 interpolation (Theorem~\ref{thm:interpolation}) gives\\
 extreme $\Rightarrow$ finite extreme.};
\node[box,text width=6cm] (algorithm) at (0,-12.3)
 {\textbf{Finite algorithm (Corollary~\ref{cor:algorithm})}\\
 Form the tight-additivity matrix and test its kernel.};
\draw[arrow] (geometry.south) -- (reconstruct.north west);
\draw[arrow] (local.south) -- (reconstruct.north east);
\draw[arrow] (reconstruct) -- (visible);
\draw[arrow] (matrix.south west) -- (visible.north east);
\draw[arrow] (finite.south) -- (4.4,-4.8) -- (competitor.east);
\draw[arrow] (visible.south) -- (contradiction.north west);
\draw[arrow] (competitor.south) -- (contradiction.north east);
\draw[arrow] (contradiction) -- (main);
\draw[arrow] (main) -- (algorithm);
\end{tikzpicture}
\caption{Proof roadmap. Arrows show the principal dependencies;
references within boxes identify additional inputs. The central geometric
step is Proposition~\ref{prop:reconstruct}. The matrix lemma moves the
remaining functional freedom to the sampling grid, where finite
extremality rules it out. Throughout the central argument, finite
extremality is assumed and $m\ge3$.}
\label{fig:proof-roadmap}
\end{figure}

The paper proceeds as follows. Section~\ref{sec:group} gives the group
problem, the finite perturbation criterion, and genuinely two-dimensional
examples. Section~\ref{sec:foundations} establishes the face geometry and
states the interval and interpolation results. After the regularity
argument in Section~\ref{sec:regularity}, Section~\ref{sec:finish} derives
the group-problem theorem from the general finite-witness theorem. Sections~\ref{sec:functional}--\ref{sec:visible-proof}
prove the structural theorem through local functional equations and geometric
reconstruction. Section~\ref{sec:algorithm} gives the finite algorithm.
The appendices retain the simpler univariate examples and the more
general overlapping-separability result, neither of which is needed in
the main proof.

\section{The group problem and finite perturbations}\label{sec:group}

Let $G$ be either $\R^2$ or a subgroup containing $\Z^2$, and let
$\mathbf f\in G\setminus\Z^2$. Write $R_{\mathbf f}(G,\Z^2)$ for the
convex hull of the finitely supported functions $y:G\to\Z_{\ge0}$ with
\[
\sum_{x\in G}x\,y(x)\in\mathbf f+\Z^2.
\]
The sum is finite. A nonnegative function $\pi:G\to\R$ is
\emph{valid} if $\sum_x\pi(x)y(x)\ge1$ for every such $y$.
It is \emph{minimal} if no different valid function is pointwise at most
$\pi$. It is \emph{extreme} if
$\pi=(\pi^1+\pi^2)/2$ for valid functions implies
$\pi^1=\pi^2=\pi$.

Let $P(\pi)$ be the set of feasible integer functions $y$ for which the
valid inequality is tight. A valid function $\pi$ is a \emph{facet} if
$P(\pi)\subseteq P(\pi')$ for a valid $\pi'$ implies $\pi'=\pi$.
Equivalently, for a minimal $\pi$ it suffices to test minimal valid
$\pi'$~\cite{bhkm}. A facet is extreme: in a midpoint representation,
each feasible $y$ tight for the midpoint must be tight for both summands,
because both corresponding sums are at least one.

\begin{theorem}[Minimality characterization, Gomory--Johnson~\cite{gj1}]
\label{thm:minimal}
A nonnegative function $\pi:G\to\R$ is minimal valid if and only if
it is zero on $\Z^2$, is subadditive, and satisfies
\[
\pi(x)+\pi(\mathbf f-x)=1\qquad(x\in G).
\]
Such a function is periodic modulo $\Z^2$ and takes values in $[0,1]$.
\end{theorem}

Periodicity follows by applying subadditivity to $x+z$ and then to
$(x+z)-z$, for $z\in\Z^2$. The bound follows from nonnegativity and
symmetry. In the finite case it is convenient to regard these as
functions on the quotient group $G/\Z^2$: two arguments represent
the same element when their difference belongs to $\Z^2$, and addition
is taken modulo $\Z^2$. In particular $G_q/\Z^2$ has $q^2$ elements.

\begin{theorem}[Facet criterion~{\cite[Theorem 3.1]{bhkm}}]
\label{thm:facet-criterion}
Let $\pi$ be minimal valid. If every minimal valid $\pi'$ satisfying
$E(\pi)\subseteq E(\pi')$ equals $\pi$, then $\pi$ is a facet.
\end{theorem}

The link with tight inequalities is elementary. If $(x,y)\in E(\pi)$,
symmetry gives
\[
 \pi(x)+\pi(y)+\pi(\mathbf f-x-y)=1.
\]
The integer vector consisting of these three arguments, with multiplicities
when arguments coincide, is feasible and tight. If $\pi'$ is minimal and
$P(\pi)\subseteq P(\pi')$, the same sum for $\pi'$ equals one.
Symmetry of $\pi'$ then gives $\pi'(x)+\pi'(y)=\pi'(x+y)$.
Thus $E(\pi)\subseteq E(\pi')$. Together with the standard reduction to
minimal competitors stated above, this proves the sufficient criterion.

\begin{lemma}[Finite perturbation criterion]\label{lem:finite}
Let $H=G/\Z^2$ be finite, and let $\varphi$ be minimal valid.
Then $\varphi$ is extreme if and only if the only $w:H\to\R$ satisfying
\begin{equation}\label{eq:finite-system}
w(0)=w(\mathbf f)=0,\qquad
w(x)+w(y)=w(x+y)\quad\text{for }(x,y)\in E(\varphi)
\end{equation}
is zero. Sums in this finite-group criterion are taken in $H$.
For a matrix $A$, we write $\ker A=\{v:Av=0\}$ for its kernel
and $\operatorname{rank}A$ for the dimension of its image.
\end{lemma}
\begin{proof}
First note that every subadditive $\psi:H\to\R$ with $\psi(0)=0$
is nonnegative: if $x$ has finite order $n$, then
$0=\psi(nx)\le n\psi(x)$.

Suppose a nonzero $w$ satisfies \eqref{eq:finite-system}.
Choose $\epsilon>0$ small enough that both
$\varphi+\epsilon w$ and $\varphi-\epsilon w$ preserve all strictly
positive subadditivity slacks of $\varphi$; there are finitely many.
Tight slacks remain zero by \eqref{eq:finite-system}, so both functions
are subadditive and hence nonnegative by the preceding observation.
Their values at $0$ and $\mathbf f$ are unchanged. Symmetry is preserved
because $(x,\mathbf f-x)\in E(\varphi)$ implies
$w(x)+w(\mathbf f-x)=w(\mathbf f)=0$.
Theorem~\ref{thm:minimal} makes both functions minimal valid, disproving
extremality of $\varphi$.

Conversely, suppose $\varphi=(\varphi^1+\varphi^2)/2$ with distinct
valid summands. Both summands are minimal. Indeed, replacing a nonminimal
summand by a strictly smaller valid function would give a valid function
strictly smaller than $\varphi$, contrary to minimality. (This argument
also applies before passage to the quotient.) Hence both summands are
periodic and normalized. At every tight subadditivity of $\varphi$, the
nonnegative slacks of the summands must both be zero. Therefore
$w=\varphi^1-\varphi$ is a nonzero solution of \eqref{eq:finite-system}.
\end{proof}

This is the usual active-constraint criterion for a vertex of a finite
polyhedron: the homogeneous equations of the tight constraints must have
trivial kernel. Finite order makes separate nonnegativity constraints
unnecessary here.

\subsection{Examples that genuinely use both coordinates}\label{sec:genuine-examples}
We now give the formulas for the surfaces introduced in
Figure~\ref{fig:genuine-examples}, with $\mathbf f=(1/4,1/4)$. A function is \emph{genuinely
two-dimensional} if it cannot be written as $h(a\cdot x)$ for a
nonzero $a\in\R^2$ and any function $h:\R\to\R$.
For a continuous piecewise linear function, two nonparallel gradients
suffice to rule out such a representation: invariance in every direction
in $\ker a$ would force every gradient to be parallel to $a$.
Figure~\ref{fig:genuine-examples} gives an extreme and a non-extreme
example, both genuinely two-dimensional and affine on $\mathcal P_4$.

\paragraph{A three-gradient extreme function.}
Let $r(k)\in\{0,1,2,3\}$ denote the residue of $k$ modulo $4$.
Define $\eta_E$ by its grid values
\[
 \eta_E(i/4,j/4)=\frac{r(i+2j)}3\qquad(i,j\in\Z),
\]
and extend affinely on each triangle of $\mathcal P_4$.
For clarity, its vertex values on one period are
\[
\begin{array}{c|ccccc}
 x_2\backslash x_1&0&1/4&1/2&3/4&1\\\hline
 1   &0&1/3&2/3&1&0\\
 3/4 &2/3&1&0&1/3&2/3\\
 1/2 &0&1/3&2/3&1&0\\
 1/4 &2/3&1&0&1/3&2/3\\
 0   &0&1/3&2/3&1&0
\end{array}
\]
These values are nonnegative and periodic, and vanish at the origin.
The residue inequality $r(a+b)\le r(a)+r(b)$ proves subadditivity
on the grid. Since $i+2j$ sends $\mathbf f$ to $3$ modulo $4$,
the identity $r(k)+r(3-k)=3$ proves symmetry there.
The interpolation theorem (Theorem~\ref{thm:interpolation}) therefore
makes $\eta_E$ minimal valid on $\R^2$.
Computing gradients on the two triangles of each grid square gives exactly
\[
 (4/3,8/3),\qquad (4/3,-8/3),\qquad (-4,-8/3).
\]
The first two are linearly independent. Hence $\eta_E$ is genuinely
two-dimensional, and the three-slope case of the $(k+1)$-slope theorem
of Basu, Hildebrand, K\"oppe, and Molinaro~\cite{bhkm} proves that it
is extreme. Here ``slope'' means a gradient vector.

Although its \emph{grid values} have a residue formula in $i+2j$,
the triangular interpolant does not factor through one linear coordinate.

\paragraph{A genuinely two-dimensional non-extreme function.}
Let $g$ be the periodic one-dimensional tent
\[
 g(t)=\begin{cases}4t,&0\le t\le1/4,\\
 \frac43(1-t),&1/4\le t\le1,
 \end{cases}
 \qquad g(t+1)=g(t),
\]
and put $\eta_N(x_1,x_2)=\tfrac12(g(x_1)+g(x_2))$.
For completeness, $g(t)=\min_{n\in\Z}p(t-n)$, where
$p(t)=\max\{4t,-4t/3\}$ is subadditive. Choosing minimizing integer
shifts for two arguments proves that $g$ is subadditive.
Its formula also gives $g(t)+g(1/4-t)=1$.
Thus both $g(x_1)$ and $g(x_2)$ are minimal valid for this same
$\mathbf f$, as is their average. They differ at $(1/4,0)$, so
$\eta_N$ is not extreme. Nevertheless $\eta_N$ is genuinely
two-dimensional: its gradients include $(2,2)$ and $(2,-2/3)$,
which are linearly independent. Being an average of two univariate
lifts does not make the resulting function a single univariate lift.

\FloatBarrier

\section{Triangulations and additive faces}\label{sec:foundations}

\subsection{Geometric notation and interpolation}
We use the triangulations and interpolation convention of
Section~\ref{sec:mesh-intro}. The three line families defining $\Pq$ are
$x_1=i/q$, $x_2=j/q$, and $x_1+x_2=k/q$, for integers $i,j,k$.
A primitive integer direction has relatively prime coordinates; any two
nonparallel primitive edge directions of $\Pq$ form a basis of $\Z^2$.
This is the unimodularity used in the triangle normalization below.

For a convex set $K$, $\operatorname{aff}K$ is its affine hull,
$\operatorname{int}K$ its interior in the ambient space, and
$\operatorname{relint}K$ its interior within $\operatorname{aff}K$.
For sets $I,J$, $I+J=\{x+y:x\in I,y\in J\}$ is their Minkowski sum;
translations and scalar multiples of sets have the analogous meaning.
We write $\operatorname{span}(d)=\{td:t\in\R\}$ for the line generated
by a nonzero vector $d$. For $x=(x_1,x_2)$, $\|x\|$ is the Euclidean
norm, $\|x\|_1=|x_1|+|x_2|$, and
$\|x\|_\infty=\max\{|x_1|,|x_2|\}$.

\begin{theorem}[Standard-triangulation interpolation~{\cite[Theorems 4.5 and 5.16]{bhk3}}]
\label{thm:interpolation}
Let $r$ be a positive integer with $\mathbf f\in G_r$. A continuous
piecewise linear function over $\mathcal P_r$ is minimal valid on
$\R^2$ if and only if its vertex restriction is minimal valid on $G_r$.
If the interpolated function is extreme on $\R^2$, its restriction is
extreme on $G_r$.
\end{theorem}
In the reverse direction of the first assertion, minimality of the
vertex restriction implies periodicity of its vertex values. Uniqueness
of affine interpolation on each triangle then gives periodicity of the
whole interpolant, so the periodicity hypothesis of the cited minimality
test is satisfied.
The second assertion also follows directly from the first: interpolate
a nontrivial midpoint decomposition of the finite restriction. Interpolation
preserves the midpoint and distinct vertex values. Applying the theorem
with $r=mq$ gives the easy finite-restriction implication of our main result.
This published theorem is specific to the standard triangulation; no such
assertion for arbitrary triangulations is needed here.

\subsection{Relations on faces}
For three faces and signs $\sigma_i\in\{\pm1\}$ define the feasible set
\[
F=\{(x_1,x_2,x_3)\in I_1\times I_2\times I_3:
             \sigma_1x_1+\sigma_2x_2+\sigma_3x_3=c\},\qquad c\in G_q.
\]
A function $u$ satisfies the associated \emph{face relation} if
\begin{equation}\label{eq:relation}
\sigma_1u(x_1)+\sigma_2u(x_2)+\sigma_3u(x_3)=0
\qquad\text{for every }(x_1,x_2,x_3)\in F.
\end{equation}
The relation is \emph{valid} when the projection of $F$ onto its $i$th
argument is exactly $I_i$ for each $i$. This requirement excludes unused
portions of a face. Original additivities have signs $(1,1,-1)$ and $c=0$.
An \emph{additive face relation of $\pi$} means a valid relation with
these original signs and $c=0$ for which
$\pi(x_1)+\pi(x_2)-\pi(x_3)=0$ throughout $F$.
These, and only these original relations, define the additivity constraints
in $V(\pi)$ and $W_{\Sigma_\pi}$ below. The more general signs and translations provide
notation for equivalent coordinate descriptions during reduction; they
do not add constraints to the chosen solution space.

\paragraph{A simultaneous relative-interior point.}
For every valid face relation, there is a feasible triple with all three
coordinates in $\operatorname{relint}I_i$. Indeed, surjectivity of the
$i$th projection supplies a feasible triple whose $i$th coordinate is
relatively interior. Average these three triples. The average is feasible
by convexity. In each coordinate, an average with positive weight on a
relative-interior point is again relatively interior: a small relative
ball around that point, scaled by its weight, remains in the convex face.
We use this observation below to check the interval lemma's hypotheses.

\begin{lemma}[Projections remain coarse faces]\label{lem:projections}
For a nonempty feasible set $F$ as above, each coordinate projection
is a face of its corresponding $I_i$.
\end{lemma}
\begin{proof}
A projection is, for example,
$I_1\cap\sigma_1(c-\sigma_2I_2-\sigma_3I_3)$.
Reflections and coarse-grid translations preserve the three line
families defining $\Pq$. A Minkowski sum of two coarse faces has
vertices in $G_q$ and all its edges in the three permitted directions:
for polygons the edge directions of a sum are among those of the
summands; the assertion also holds for sums involving segments and
points. Its supporting lines therefore belong to these same grid line
families. It is a union of coarse faces. This is also true when the sum
has lower dimension.
No such grid line cuts the relative interior of a coarse triangle or
edge, except when the line contains that entire edge. Intersecting the
sum with $I_1$ consequently gives a face of $I_1$, or the empty set.
The other projections are identical in form.
\end{proof}

\begin{lemma}[Finite representation of additivity]\label{lem:additive-faces}
For a continuous piecewise linear minimal valid $\pi$ over $\Pq$,
$E(\pi)$ is represented by the valid additive face relations of $\pi$.
There are finitely many such relations modulo integer translations of
the first two arguments and the corresponding translation of their sum.
\end{lemma}
\begin{proof}
Given $(x,y)\in E(\pi)$, choose the smallest coarse faces $I,J,K$
containing $x,y,x+y$. The triple lies in the relative interior of the
feasible set $F$ on these faces: all face inequalities not identically
tight on the relevant faces are strict at the triple.
The affine function $\pi(x_1)+\pi(x_2)-\pi(x_3)$ is nonnegative on $F$
and vanishes at that relative-interior point. It is therefore zero on $F$.
By Lemma~\ref{lem:projections}, the projections are faces of $I,J,K$;
since they contain relative-interior points of those faces, they equal
the whole faces. Thus the relation is valid. The converse follows from
its definition. Finally, after putting the first two faces in a fixed
bounded fundamental region, the third lies in their bounded sum. Local
finiteness of the triangulation proves finiteness.
\end{proof}

The following classification is consistent with~\cite[Lemma 4.9]{bhk3}.
We include a direct proof using only validity and the three edge directions
of $\Pq$; no classification result from that paper is needed.

\begin{lemma}[Classification of face relations]\label{lem:types}
Up to permutation, the faces of a valid relation are:
\begin{enumerate}
\item three vertices;
\item a vertex and two parallel edges;
\item three edges of distinct directions;
\item a vertex and two triangles;
\item an edge and two triangles;
\item two edges of distinct directions and a triangle;
\item three parallel edges, or three triangles.
\end{enumerate}
\end{lemma}
\begin{proof}
Every coarse face is a vertex, an edge, or a triangle. There are only
three cases to consider.

\emph{A vertex occurs.}
Permute the arguments so that $I_1=\{p\}$. Solving the spatial equation
and using validity in both remaining arguments gives the equality
\[
I_3=\sigma_3(c-\sigma_1p)-\sigma_3\sigma_2I_2.
\]
Thus $I_2$ and $I_3$ are translates or point reflections of one another.
They are either both vertices, both parallel edges, or both triangles.
These are exactly types 1, 2, and 4.

\emph{No vertex occurs, but two parallel edges occur.}
Permute them into the first two positions. The set
$\sigma_1I_1+\sigma_2I_2$ lies on a line parallel to those edges.
Validity forces
\[
I_3\subseteq\sigma_3(c-\sigma_1I_1-\sigma_2I_2).
\]
Hence $I_3$ lies on a parallel line. It cannot be a triangle, and vertices
have been excluded, so it is a parallel edge. This is the edge case of
type 7.

\emph{Neither of the preceding cases occurs.}
All faces are edges or triangles, and any two edges have different
directions. Count the triangles: zero gives three edges of distinct
directions (type 3); one gives two nonparallel edges and a triangle
(type 6); two gives an edge and two triangles (type 5); and three gives
the triangle case of type 7. The cases exhaust all possibilities.
\end{proof}

\subsection{The ordinary interval lemma}
We use the following published convex-domain form of the interval
lemma. It concerns ordinary additive equations; no overlapping-separability
conclusion is assumed.

\begin{theorem}[Convex-domain interval lemma~{\cite[Theorem 1.7 and Corollary 2.14]{bhk3}}]
\label{thm:interval}
Let $a,b,c:\R^k\to\R$ be continuous and satisfy
$a(x)+b(y)=c(x+y)$ on a nonempty convex set $\Omega\subseteq\R^k\times\R^k$.
Write $p_1(x,y)=x$, $p_2(x,y)=y$, $p_3(x,y)=x+y$.
\begin{enumerate}
\item If $\Omega$ is full dimensional, the three functions are affine
with a common gradient on their respective projections.
\item More generally, let $L$ be a linear subspace with
$(L\times L)+\Omega\subseteq\operatorname{aff}\Omega$.
At any $(x_0,y_0)\in\operatorname{relint}\Omega$, there is a common
gradient for the restrictions to
\[
(x_0+L)\cap p_1\Omega,\quad (y_0+L)\cap p_2\Omega,\quad
(x_0+y_0+L)\cap p_3\Omega.
\]
\end{enumerate}
In the first assertion, affine behavior on projection interiors extends
to the projections by continuity.
\end{theorem}

For signed face relations, set $z_i=\sigma_i x_i$ and absorb the signs
and the translation $c$ into the three scalar functions. This changes
the relation to the displayed ordinary additive equation and permits
application of Theorem~\ref{thm:interval}. In all applications below the
functions are continuous; the boundedness needed in the usual local
interval-lemma argument follows on the compact faces.

For the main implication define the single fixed space
\[
V(\pi)=\{u\in C(\R^2):u\text{ is periodic},\ u(0)=u(\mathbf f)=0,
\ u(x)+u(y)=u(x+y)\text{ on }E(\pi)\}.
\]
Here $C(\R^2)$ denotes the continuous real-valued functions. By
Lemma~\ref{lem:additive-faces}, its additivity conditions are precisely
the coarse additive face relations. We impose continuity explicitly,
rather than identifying this space with all algebraic solutions.

\section{Regularity of a facet competitor}\label{sec:regularity}

\begin{lemma}\label{lem:regularity}
If $\pi'$ is minimal valid and $E(\pi)\subseteq E(\pi')$, then $\pi'$ is
Lipschitz continuous. In particular, $\pi'-\pi\in V(\pi)$.
\end{lemma}
\begin{proof}
Choose $\delta>0$ so that $t\mapsto\pi(td)$ is linear on $[0,\delta]$
for each $d\in\{e_1,-e_1,e_2,-e_2\}$. This is possible because $\pi$ is
piecewise linear over $\Pq$ and $\pi(0)=0$.
For $s,t\ge0$ with $s+t\le\delta$, the pair $(sd,td)$ belongs to $E(\pi)$.
Thus $g_d(t)=\pi'(td)$ satisfies
\[
g_d(s+t)=g_d(s)+g_d(t).
\]
Since $g_d\ge0$, it is nondecreasing. The usual rational subdivision
argument then gives $g_d(t)=c_dt$ on $[0,\delta]$ for some finite
$c_d\ge0$.

Put $C=\max_d c_d$. If $\|h\|_\infty\le\delta$, subadditivity along
the two signed coordinate directions gives
\[
0\le\pi'(h)\le C\|h\|_1,\qquad
0\le\pi'(-h)\le C\|h\|_1.
\]
Subadditivity also gives, for every $x$,
\[
-\pi'(-h)\le\pi'(x+h)-\pi'(x)\le\pi'(h).
\]
Hence the increment is bounded in absolute value by $C\|h\|_1$.
Subdividing a general increment into sufficiently small equal increments
proves global Lipschitz continuity. The remaining assertions follow from
normalization, periodicity, and the inclusion of additivity domains.
\end{proof}

\begin{remark}
This lemma concerns a minimal valid competitor, not an arbitrary member of
the algebraic additivity space. That distinction is necessary: if
$a:\R\to\R$ is a nonzero additive function with $a(1)=0$, then
$u(x_1,x_2)=a(x_1)$ is periodic, vanishes at all rational points, and
satisfies every ordinary additivity equation. Such a function need not be
continuous. These functions are excluded from $V(\pi)$ and do not arise as
the differences in Lemma~\ref{lem:regularity}.
\end{remark}

\section{Finite witnesses for face equations}\label{sec:finish}
The structural result concerns continuous solutions of face equations.
No minimal valid function is needed in its statement or proof.

\subsection{The structural theorem}
Fix a positive integer $q$. Let $\Sigma$ be a family of triples
$(I,J,K)$ of faces of $\Pq$. For each triple require that the feasible set
\[
 F(I,J,K)=\{(x,y,z)\in I\times J\times K:x+y=z\}
\]
projects onto the whole of each of $I,J,K$. Thus these are valid face
relations in the sense of Section~\ref{sec:foundations}.
Assume that $\Sigma$ is invariant under
\[
 (I,J,K)\longmapsto(I+a,J+b,K+a+b),\qquad a,b\in\Z^2,
\]
and has finitely many triples modulo these translations. Equivalently,
we may specify finitely many representative triples and impose all their
integer translates. Define
\[
\begin{split}
 W_\Sigma=\{u\in C(\R^2):\;&u(x+a)=u(x)\quad(x\in\R^2,a\in\Z^2),\\
 &u|_{G_q}=0,\\
 &u(x)+u(y)=u(z)\quad\bigl((x,y,z)\in F(I,J,K),\ (I,J,K)\in\Sigma\bigr)\}.
\end{split}
\]
In particular, the equations need not be the tight additivities of any
subadditive function.

\begin{theorem}[Finite witnesses for face equations]\label{thm:finite-witness}
For every such family $\Sigma$ and every integer $m\ge3$, the following
are equivalent:
\begin{enumerate}
\item $W_\Sigma\ne\{0\}$;
\item there is $v\in W_\Sigma$, piecewise linear over $\Pm$, with
$v|_{G_{mq}}\ne0$.
\end{enumerate}
\end{theorem}

The implication (2)$\Rightarrow$(1) is immediate. We prove the converse
in Sections~\ref{sec:functional}--\ref{sec:visible-proof}: either a free
triangle interior or an edge solution supplies a piecewise linear witness.
The theorem asserts existence of a new witness; it does not assert that
sampling detects every nonzero member of $W_\Sigma$.

\subsection{Application to extremality and facetness}
Return to the minimal valid function $\pi$ of Theorem~\ref{thm:main}.
Let $\Sigma_\pi$ consist of all its valid additive face triples.
Lemma~\ref{lem:additive-faces} and periodicity show that this family
satisfies the structural theorem's hypotheses, and that
\[
 W_{\Sigma_\pi}=\{u\in V(\pi):u|_{G_q}=0\}.
\]
A witness's nonzero finite restriction suffices for the argument below.
We do not need to establish directly that adding or subtracting a small
multiple of it preserves validity on $\R^2$; Lemma~\ref{lem:finite}
supplies the contradiction on the finite group.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The implications (1)$\Rightarrow$(2) and (2)$\Rightarrow$(3) are the
facet implication from Section~\ref{sec:group} and
Theorem~\ref{thm:interpolation}, applied with $r=mq$.
Assume (3). We prove (1) using Theorem~\ref{thm:facet-criterion}.

Let $\pi'$ be any minimal valid function with
$E(\pi)\subseteq E(\pi')$, and put $u=\pi'-\pi$.
Lemma~\ref{lem:regularity} gives $u\in V(\pi)$.
Every additive pair for $\pi|_{G_{mq}}$ is an additive pair for $\pi$,
so $u|_{G_{mq}}$ satisfies the homogeneous equations of Lemma~\ref{lem:finite}. By (3),
\[
u|_{G_{mq}}=0.
\]
In particular $u|_{G_q}=0$, and hence $u\in W_{\Sigma_\pi}$.

Suppose $u\ne0$. By Theorem~\ref{thm:finite-witness} there is a new function
$v\in W_{\Sigma_\pi}$ whose restriction to $G_{mq}$ is nonzero. Since $v$ satisfies
all additive face relations of $\pi$, its restriction satisfies every
homogeneous additivity equation for $\pi|_{G_{mq}}$. Moreover
$v(0)=v(\mathbf f)=0$ because $0,\mathbf f\in G_q$.
This contradicts (3) and Lemma~\ref{lem:finite}.
Thus $u=0$ and $\pi'=\pi$. Theorem~\ref{thm:facet-criterion} proves (1).
\end{proof}

\begin{remark}[Why the oversampling threshold appears]
There are two uses of $m\ge3$: an elementary triangle has an interior
point of $G_{mq}$, and the two edge parameters $1/m$ and $1-1/m$ are
distinct. At $m=2$ the first construction is unavailable, and the midpoint
cannot detect the antisymmetric edge mode. This explains the threshold in
this proof; it is not by itself a counterexample for $m=2$.
\end{remark}

\section{Two elementary functional-equation lemmas}\label{sec:functional}

\subsection{The normalized triangle case}
\begin{lemma}[Two separability relations on a triangle]\label{lem:two}
Let $T=\{(s,t):s,t\ge0,\ s+t\le1\}$, and let $u$ be continuous on $T$
and zero at its vertices. Set
\[
a(s)=u(s,0),\qquad b(t)=u(0,t),\qquad c(t)=u(1-t,t).
\]
The pair of identities
\begin{equation}\label{eq:two}
u(s,t)=a(s)+b(t),\qquad u(s,t)=a(s+t)+c(t)
\end{equation}
on $T$ is equivalent to the first identity together with $a\equiv0$
(see Figure~\ref{fig:two-formulas}).
The corresponding assertion holds for any two distinct canonical
separability relations on a triangle: their common edge restriction is zero.
\end{lemma}
\begin{proof}
At $s=0$, the two identities give $b(t)=a(t)+c(t)$. Substitution in
\eqref{eq:two} gives
\[
a(s+t)=a(s)+a(t),\qquad s,t\ge0,\ s+t\le1.
\]
Continuity and rational subdivision imply $a(s)=s a(1)=0$.
Conversely, the first identity and $a=0$ give $u(s,t)=b(t)$ and
$c(t)=b(t)$, proving the second identity. An affine change of coordinates
permuting the vertices reduces any other pair to this one.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.48\textwidth}
\centering
\begin{tikzpicture}[x=4cm,y=4cm,font=\small]
\fill[traceblue!4] (0,0)--(1,0)--(0,1)--cycle;
\draw[proofedge] (0,0)--(1,0)--(0,1)--cycle;
\draw[traceA] (0,0)--(1,0);
\draw[traceB] (0,0)--(0,1);
\draw[guide,traceblue] (.28,0)--(.28,.32);
\draw[guide,traceorange] (0,.32)--(.28,.32);
\node[proofdot] at (.28,.32) {};
\node[above right] at (.28,.32) {$(s,t)$};
\fill[traceblue] (.28,0) circle (1.5pt);
\fill[traceorange] (0,.32) circle (1.5pt);
\node[below,traceblue] at (.28,0) {$a(s)$};
\node[left,traceorange] at (0,.32) {$b(t)$};
\node[above] at (0,1) {$(0,1)$};
\node[below right] at (1,0) {$(1,0)$};
\node[below left] at (0,0) {$0$};
\end{tikzpicture}

\small First formula: $u(s,t)=a(s)+b(t)$.
\end{minipage}\hfill
\begin{minipage}[t]{.48\textwidth}
\centering
\begin{tikzpicture}[x=4cm,y=4cm,font=\small]
\fill[traceblue!4] (0,0)--(1,0)--(0,1)--cycle;
\draw[proofedge] (0,0)--(1,0)--(0,1)--cycle;
\draw[traceA] (0,0)--(1,0);
\draw[traceB] (1,0)--(0,1);
\draw[guide,traceblue] (.60,0)--(.28,.32);
\draw[guide,traceorange] (.28,.32)--(.68,.32);
\node[proofdot] at (.28,.32) {};
\node[above left] at (.28,.32) {$(s,t)$};
\fill[traceblue] (.60,0) circle (1.5pt);
\fill[traceorange] (.68,.32) circle (1.5pt);
\node[below,traceblue] at (.60,0) {$a(s+t)$};
\node[above right,traceorange] at (.68,.32) {$c(t)$};
\node[above] at (0,1) {$(0,1)$};
\node[below right] at (1,0) {$(1,0)$};
\node[below left] at (0,0) {$0$};
\end{tikzpicture}

\small Second formula: $u(s,t)=a(s+t)+c(t)$.
\end{minipage}
\caption{Two formulas for the same interior value (Lemma~\ref{lem:two}).
The common bottom edge is blue; dashed segments show which edge values
enter each formula. At $s=0$, equality gives $b(t)=a(t)+c(t)$.
Substitution forces $a(s+t)=a(s)+a(t)$, so continuity and zero endpoint
values give $a\equiv0$. The diagrams use a sample point with $s+t<1$.}
\label{fig:two-formulas}
\end{figure}

\subsection{Reflection equations and finite sampling}

\begin{lemma}[One matrix for all edge parameters]\label{lem:matrix}
Let $A,B\in\R^{r\times\ell}$ and put
\[
M=\begin{pmatrix}A&B\\ B&A\end{pmatrix}.
\]
The equations
\begin{equation}\label{eq:edge-system}
Af(t)+Bf(1-t)=0\qquad(0\le t\le1)
\end{equation}
have a nonzero solution if and only if $\ker M\ne\{0\}$.
Whenever this holds, for every integer $m\ge3$ there is a continuous
piecewise linear solution, with breakpoints in $m^{-1}\Z$, zero at the
endpoints and nonzero at one of $1/m,1-1/m$.
\end{lemma}
\begin{proof}
Write the equation at $t$ and $1-t$ together:
\[
M\binom{f(t)}{f(1-t)}=0.
\]
A nonzero solution therefore gives a nonzero vector $(a,b)\in\ker M$.
Conversely, fix $m\ge3$ and a nonzero $(a,b)\in\ker M$. Set
\[
 h_m(t)=\max\{0,1-m|t-1/m|\},\qquad
 f(t)=a h_m(t)+b h_m(1-t)\quad(0\le t\le1).
\]
The two block equations give
\[
 Af(t)+Bf(1-t)
 =(Aa+Bb)h_m(t)+(Ab+Ba)h_m(1-t)=0.
\]
The function is continuous piecewise linear with breakpoints in
$m^{-1}\Z$. Since $m\ge3$, its endpoint values are zero and
$f(1/m)=a$, $f(1-1/m)=b$. At least one of these values is nonzero.
Figure~\ref{fig:reflected-hats} illustrates this construction.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=10cm,y=1.8cm,font=\small]
\foreach \t in {0,.2,.4,.6,.8,1} {
  \draw[black!15] (\t,0)--(\t,1.05);
  \draw (\t,.025)--(\t,-.025);
}
\draw[-{Stealth}] (0,0)--(1.06,0) node[right] {$t$};
\draw[-{Stealth}] (0,0)--(0,1.2);
\draw[traceA] (0,0)--(.2,1)--(.4,0)--(1,0);
\draw[traceB,dashed] (0,0)--(.6,0)--(.8,1)--(1,0);
\node[above,traceblue] at (.2,1) {$h_5(t)$};
\node[above,traceorange] at (.8,1) {$h_5(1-t)$};
\draw[{Stealth}-{Stealth},black!65] (.34,.78)--(.66,.78)
 node[midway,above] {$t\leftrightarrow1-t$};
\node[below] at (0,0) {$0$};
\node[below] at (.2,0) {$1/5$};
\node[below] at (.4,0) {$2/5$};
\node[below] at (.6,0) {$3/5$};
\node[below] at (.8,0) {$4/5$};
\node[below] at (1,0) {$1$};
\node[left] at (0,1) {$1$};
\node[align=center] at (.5,-.62)
 {$f(t)=a\,h_5(t)+b\,h_5(1-t)$,\quad $(a,b)\in\ker M$\\[3pt]
  $f(1/5)=a$,\qquad $f(4/5)=b$};
\end{tikzpicture}
\caption{A kernel vector becomes an edge function
(Lemma~\ref{lem:matrix}). The two scalar hats are reflected copies;
their coefficients $a,b\in\R^\ell$ satisfy the block equations of $M$.
These equations make the resulting vector-valued function satisfy
all edge relations at every parameter, while its two peak samples
recover the coefficients. The example uses $m=5$; the same construction
works for every $m\ge3$, even when the supports overlap.}
\label{fig:reflected-hats}
\end{figure}

\begin{remark}
The matrices $A+B$ and $A-B$ result from adding and subtracting the two
block rows. This is an optional diagonalization; the proof needs only
that the same matrix $M$ governs every reflected pair of parameters.
No representation theory is needed.
\end{remark}

\FloatBarrier
\section{Geometric reduction and reconstruction}\label{sec:geometry}

We now prove the geometric step for an arbitrary family $\Sigma$ from
Theorem~\ref{thm:finite-witness}. Throughout this section, every function
under consideration is continuous and is zero on $G_q$. We work with one
copy of each face modulo $\Z^2$, keeping the integer translations in maps
between faces. All edge functions are retained throughout the reduction.

Face relations and their validity are defined in
Section~\ref{sec:foundations}. Lemma~\ref{lem:types} lists all possible
types. We reduce each relation selected by $\Sigma$, using only the
ordinary interval lemma and elementary substitutions. No step uses
minimality or the existence of an underlying function $\pi$.

\subsection{Boundary coordinates}

For a triangle $K$ with vertices $v,v+d_1,v+d_2$, its canonical
separability relation at $v$ is
\begin{equation}\label{eq:sep}
u(v+s d_1+t d_2)=a(s)+b(t),\qquad (s,t)\in T,
\end{equation}
where $T=\{s,t\ge0:s+t\le1\}$ and
$a(s)=u(v+s d_1)$, $b(t)=u(v+t d_2)$ are its actual boundary traces.
Figure~\ref{fig:boundary-elimination} shows the reconstruction and its
third-edge compatibility condition. Each triangle has three such relations,
one for each vertex. We do not
assume that all three hold.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.48\textwidth}
\centering
\begin{tikzpicture}[x=3.8cm,y=3.8cm,font=\small]
\fill[traceblue!6] (0,0)--(1,0)--(0,1)--cycle;
\draw[proofedge] (0,0)--(1,0)--(0,1)--cycle;
\draw[traceA] (0,0)--(1,0);
\draw[traceB] (0,0)--(0,1);
\node at (.34,.40) {$a(s)+b(t)$};
\node[below,traceblue] at (.5,0) {$a(s)$};
\node[left,traceorange] at (0,.5) {$b(t)$};
\node[above] at (0,1) {$v+d_2$};
\node[right] at (1,0) {$v+d_1$};
\node[below left] at (0,0) {$v$};
\end{tikzpicture}

\small Interior values are determined.
\end{minipage}\hfill
\begin{minipage}[t]{.48\textwidth}
\centering
\begin{tikzpicture}[x=3.8cm,y=3.8cm,font=\small]
\draw[proofedge] (0,0)--(1,0)--(0,1)--cycle;
\draw[traceA] (0,0)--(1,0);
\draw[traceB] (0,0)--(0,1);
\draw[guide,traceblue] (.62,0)--(.62,.38);
\draw[guide,traceorange] (0,.38)--(.62,.38);
\node[proofdot] at (.62,.38) {};
\node[above right] at (.62,.38) {$c(t)$};
\node[below,traceblue] at (.62,0) {$a(1-t)$};
\node[left,traceorange] at (0,.38) {$b(t)$};
\node[above] at (0,1) {$v+d_2$};
\node[right] at (1,0) {$v+d_1$};
\node[below left] at (0,0) {$v$};
\end{tikzpicture}

\small Retain $c(t)=a(1-t)+b(t)$.
\end{minipage}
\caption{Eliminate a separable triangle interior, retaining all three
edges. On the third edge, $s=1-t$, so its compatibility equation is
exactly $c(t)=a(1-t)+b(t)$. Conversely, this equation makes the interior
formula agree with the third edge; zero vertex values ensure agreement
with the other two edges. The diagram is in normalized triangle
coordinates.}
\label{fig:boundary-elimination}
\end{figure}

\begin{lemma}[Canonical form of a two-edge relation]\label{lem:canonical}
A valid relation \eqref{eq:relation} on two nonparallel edges $I,J$ and
a triangle $K$ is equivalent to two signed identifications of edge
functions and one canonical separability relation on $K$.
\end{lemma}
\begin{proof}
Initially parameterize $I$ and $J$ by $p+s a_0$ and $r+t b_0$ with
$s,t\in[0,1]$. Solving the spatial equation for the triangle variable gives
\[
z=z_0+s d_1+t d_2,\qquad
z_0=\sigma_3(c-\sigma_1p-\sigma_2r),\quad
 d_1=-\sigma_3\sigma_1a_0,\quad
 d_2=-\sigma_3\sigma_2b_0.
\]
Any two nonparallel primitive directions of $\Pq$ form a unimodular
basis after multiplication by $q$. Thus the inverse affine coordinate map
takes $G_q$ bijectively onto $\Z^2$ in parameter coordinates.
Validity implies that the inverse image $S$ of $K$ is contained in
$[0,1]^2$: every point of $K$ must have its unique decomposition with
arguments in $I$ and $J$. Its three vertices are distinct integer points
of this square, hence are three of the four corners. Reverse either
edge parameter if necessary. Then $S=T$ and its common corner is $(0,0)$.
Renaming the endpoints and directions, we therefore have
\[
x=p+s a_0,\quad y=r+t b_0,\quad z=v+s d_1+t d_2,
\qquad (s,t)\in T.
\]
Put $i(s)=u(p+s a_0)$ and $j(t)=u(r+t b_0)$.
Because $i(0)=j(0)=0$, restricting the functional equation to $t=0$ and
$s=0$ gives the necessary edge identifications
\begin{equation}\label{eq:edge-identifications}
a(s)=-\sigma_3\sigma_1i(s),\qquad
b(t)=-\sigma_3\sigma_2j(t).
\end{equation}
Substituting these into the original equation gives exactly
\eqref{eq:sep}. Conversely, \eqref{eq:edge-identifications} and
\eqref{eq:sep} imply that equation for every $(s,t)\in T$.
This proves both directions, with arbitrary signs and orientations.
\end{proof}

\begin{lemma}[Reduction of an edge and two triangles]\label{lem:direction}
A valid original additive relation on an edge $I$ and triangles $J,K$
is equivalent, among the functions under consideration, to the following
constraints: the function on $I$ is zero; each triangle function is
constant along fibers parallel to $I$; and their transverse boundary
traces satisfy a signed identification with parameter $t$ or $1-t$.
Directional constancy on each triangle can itself be expressed as one
canonical separability relation and a zero constraint on its edge
parallel to $I$.
\end{lemma}
\begin{proof}
Figure~\ref{fig:fibers} illustrates the reduction.
Let $d$ be the edge direction. The projection interval lemma applied in
$L=\spanop(d)$ makes the edge function affine and relates its slope to
the directional slopes on the triangle slices. Here is why its hypotheses
apply. In signed coordinates the spatial relation is $z_1+z_2+z_3=c$;
the first argument ranges over an edge parallel to $d$. The affine hull
of its feasible set permits independent variations in direction $d$ of
the first two arguments, with the third adjusting by their negative sum.
The simultaneous relative-interior observation in
Section~\ref{sec:foundations} supplies a feasible triple with all three
arguments relatively interior. The required two directional
variations are therefore feasible locally, and belong to the affine hull.
The signed changes of variables do not affect the interval lemma.
Thus Theorem~\ref{thm:interval}(2) applies with the stated subspace.

At every relative-interior base triple, the slice of the first
projection in direction $L$ is the whole edge $I$. Thus the interval
lemma makes the edge function affine on $I$. Its zero endpoints force
both its values and its directional slope to vanish. Every subsequent
application has that same edge as its first slice, so its common
directional slope must again be zero, even when the transverse base
point changes. Hence the function is constant on every interior slice
of either triangle parallel to $d$. The identity
$p_i(\operatorname{relint}F)=\operatorname{relint}(p_iF)$ for a linear
projection of a nonempty convex set shows that these slices exhaust
the triangle interiors. Continuity extends the conclusion to the
boundaries. In particular, the triangle edges parallel to $d$ are zero.

To identify the exact remaining constraint, choose a primitive integer
linear functional $n$ with $n(d)=0$; according to the direction of $I$,
we may take $n(x)=x_2$, $x_1$, or $x_1+x_2$.
On every elementary triangle the range of $n$ is an interval of length
$1/q$. It is constant, say $\alpha$, on $I$. Applying $n$ to the spatial
relation gives
\begin{equation}\label{eq:transverse}
n(z)=\sigma_3\bigl(n(c)-\sigma_1\alpha-\sigma_2 n(y)\bigr),
\qquad y\in J,\quad z\in K.
\end{equation}
Validity in both triangle arguments implies that this affine map takes
$n(J)$ onto $n(K)$. Its slope is $\pm1$. Choose a transverse edge on
each triangle. Each such edge meets every parallel fiber once. Parameterize
these edges affinely by $y(t)$ and $z(t)$, choosing their orientations so
that \eqref{eq:transverse} pairs $y(t)$ with $z(t)$. With independently
fixed orientations the second parameter is instead either $t$ or $1-t$.

Because the triangle functions are constant on fibers and $u|_I=0$,
the original functional relation is equivalent to
\begin{equation}\label{eq:transverse-trace}
\sigma_2u(y(t))+\sigma_3u(z(t))=0\qquad(0\le t\le1).
\end{equation}
For necessity, given $y(t)$, validity supplies a feasible triple whose
third argument has the transverse coordinate of $z(t)$; directional
constancy gives \eqref{eq:transverse-trace}. For sufficiency, every
feasible triple has paired transverse coordinates, so the same identity
proves its functional equation.

Finally write either triangle as $v+s d_1+t d_2$ with its parallel edge
in direction $d_1$ and its chosen transverse edge in direction $d_2$.
Directional constancy and vertex zeros say exactly
$u(v+s d_1+t d_2)=b(t)$ and $a\equiv0$.
These are equivalent to \eqref{eq:sep} together with $a\equiv0$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[x=3cm,y=3cm]
\fill[traceblue!4] (0,0)--(1,0)--(0,1)--cycle;
\draw[proofedge] (0,0)--(1,0)--(0,1)--cycle;
\draw[traceA] (0,0)--(0,1);
\draw[zerogray,line width=1.6pt] (0,0)--(1,0);
\foreach \t in {.2,.4,.6,.8}{
  \draw[guide,traceblue] (0,\t)--({1-\t},\t);
  \fill[traceblue] (0,\t) circle (1.2pt);
}
\node at (.33,.38) {$J$};
\node[left,traceblue] at (0,.6) {$j(t)$};
\node[below] at (.5,0) {$0$};
\end{scope}
\draw[-{Stealth},thick] (3.5,1.4)--(5.4,1.4)
 node[midway,above,align=center] {match transverse\\coordinates};
\begin{scope}[shift={(6,0)},x=3cm,y=3cm]
\fill[traceblue!4] (0,0)--(1,0)--(0,1)--cycle;
\draw[proofedge] (0,0)--(1,0)--(0,1)--cycle;
\draw[traceA] (0,0)--(0,1);
\draw[zerogray,line width=1.6pt] (0,0)--(1,0);
\foreach \t in {.2,.4,.6,.8}{
  \draw[guide,traceblue] (0,\t)--({1-\t},\t);
  \fill[traceblue] (0,\t) circle (1.2pt);
}
\node at (.33,.38) {$K$};
\node[right,traceblue,align=left] at (.48,.7) {$k(t)$ or\\$k(1-t)$};
\node[below] at (.5,0) {$0$};
\end{scope}
\node[align=center] at (4.5,-1.05)
 {$u|_I=0,\qquad \sigma_2j(t)+\sigma_3k(\rho(t))=0,
 \qquad \rho(t)\in\{t,1-t\}$};
\end{tikzpicture}
\caption{An edge--triangle--triangle relation reduces to transverse
traces. Shown after separate normalization of the two triangles, the
horizontal dashed segments are fibers on which the function is constant.
Each triangle is determined by one transverse edge; its parallel bottom
edge is zero. The spatial relation pairs transverse coordinates, possibly
reversing their orientation. The original edge $I$ is also zero and is
not shown.}
\label{fig:fibers}
\end{figure}
\FloatBarrier

\subsection{Assembling the reduction}

The following table summarizes the local replacements. Every replacement
is an equivalence for continuous functions with zero coarse vertex values;
the proof below assembles them and verifies reconstruction.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{.31\textwidth}p{.62\textwidth}@{}}
\hline
\textbf{Face relation}&\textbf{Equivalent constraints}\\\hline
Three triangles or three parallel edges&
Zero on the participating faces (Theorem~\ref{thm:interval}).\\
Vertex and two triangles&
Signed identification of triangle functions; see \eqref{eq:transport}.\\
Two nonparallel edges and a triangle&
Boundary identifications and one canonical separability formula
(Lemma~\ref{lem:canonical}).\\
Edge and two triangles&
Zero on the edge, constancy along parallel fibers, and a transverse
boundary identification (Lemma~\ref{lem:direction}).\\
Remaining edge relations&
Linear equations in edge traces at $t$ and $1-t$; see the
``One parameter on every edge'' step below.\\
Three vertices&Automatic because vertex values are zero.\\\hline
\end{tabular}
\end{center}

\begin{proposition}[Reduction to edge equations and free interiors]
\label{prop:reconstruct}
Fix an arbitrary family $\Sigma$ as in Theorem~\ref{thm:finite-witness},
and abbreviate $W=W_\Sigma$.
There is a finite reduction modulo periodicity with these properties:
\begin{enumerate}
\item Every coarse edge is retained, with zero endpoint values. All
remaining equations on its traces have the form
$Af(t)+Bf(1-t)=0$ for fixed finite matrices $A,B$.
\item Retained triangles are either identically zero or have free
interiors subject only to their prescribed boundary values. All removed
triangle interiors have unique reconstruction formulas. Thus, in the
absence of free interiors, a nonzero member of $W$ has nonzero edge data.
\item Every set of reduced continuous data satisfying the edge equations,
with compatible boundary values on retained triangles, reconstructs to a
member of $W$ without changing any retained value. Piecewise linear data
on $\Pm$ reconstruct to a piecewise linear function on $\Pm$.
\end{enumerate}
\end{proposition}
\begin{proof}
We first replace local equations, then identify copies of triangles,
and finally eliminate the remaining separable interiors. A constraint
that a face is zero is always kept, including its boundary consequences.

\paragraph{Local equations.}
Three-vertex relations are automatic. For three triangles the
full-dimensional interval lemma makes each function affine, hence zero
by its vertex values. To see full dimensionality in the two independent
arguments, use the simultaneous relative-interior observation in
Section~\ref{sec:foundations}. All three arguments are then interior, so the first two can be varied independently in a
neighborhood while the third adjusts according to the spatial equation.
The same reasoning in the common line applies to three
parallel edges. Replace these relations by zero constraints on their
faces, an equivalent replacement.

Use Lemma~\ref{lem:direction} on every edge--triangle--triangle relation,
and Lemma~\ref{lem:canonical} on every two-edge--triangle relation.
The constraints now consist only of zero faces, edge equations,
canonical separability relations on single triangles, and
vertex--triangle--triangle identifications. No operation in this stage
requires any relation introduced at a later stage.

\paragraph{Copies of triangles and consistency of cycles.}
A relation with arguments $\{p\},J,K$ is, since $u(p)=0$, exactly
\begin{equation}\label{eq:transport}
g(x)=\varepsilon x+d\in K,\qquad
u_K(g(x))=\varepsilon u_J(x)\quad(x\in J),
\qquad
\varepsilon=-\sigma_2\sigma_3,\quad
 d=\sigma_3(c-\sigma_1p).
\end{equation}
Validity says $g(J)=K$. In particular $g$ maps corresponding edges
bijectively, preserves $G_q$, and preserves the refined triangulations.

Form the finite graph whose vertices are triangle representatives modulo
$\Z^2$ and whose edges are these identifications. In each connected
component choose a root and a spanning tree. Along tree paths compose
\eqref{eq:transport}; this expresses every triangle function as a signed
copy of the root function. Record the boundary-edge equations from every
graph edge, including those outside the tree.

We verify that no non-tree edge imposes a missing interior condition.
Following a closed path gives a map $x\mapsto\varepsilon x+d$ from a
root triangle to one of its integer translates, with value multiplier
$\varepsilon$. Subtract that integer translation. A bounded triangle
cannot be mapped onto itself by a nonzero translation, nor by a central
reflection: a nondegenerate triangle is not centrally symmetric.
The resulting spatial map is therefore the identity, with
$\varepsilon=1$. Crucially, each transport has the same sign in its
spatial linear part and its value multiplier, so their compositions do
too. An identity spatial cycle cannot carry a negative value multiplier.
By periodicity its equation on function values is also the identity.
Consequently every graph edge is satisfied by the tree reconstruction.
Figure~\ref{fig:triangle-transport} illustrates the sign consistency.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.55cm,y=1.55cm,font=\small]
\fill[traceblue!8] (0,0)--(1,0)--(0,1)--cycle;
\fill[traceorange!8] (3,1)--(2,1)--(3,0)--cycle;
\fill[traceblue!8] (4,0)--(5,0)--(4,1)--cycle;
\draw[proofedge] (0,0)--(1,0)--(0,1)--cycle;
\draw[proofedge] (3,1)--(2,1)--(3,0)--cycle;
\draw[proofedge] (4,0)--(5,0)--(4,1)--cycle;
\node[proofdot] at (.25,.3) {};
\node[proofdot] at (2.75,.7) {};
\node[proofdot] at (4.25,.3) {};
\node[right] at (.25,.3) {$u$};
\node[left] at (2.75,.7) {$-u$};
\node[right] at (4.25,.3) {$u$};
\node[below] at (.45,-.05) {root $K_0$};
\node[below] at (2.55,-.05) {$K_1$};
\node[below] at (4.45,-.05) {$K_2$};
\draw[traceA,-{Stealth}] (.55,1.22) to[bend left=18]
 node[above] {$g_1(x)=-x+d_1$} (2.45,1.22);
\draw[traceA,-{Stealth}] (2.65,1.22) to[bend left=18]
 node[above] {$g_2(x)=-x+d_2$} (4.55,1.22);
\draw[traceorange,dashed,-{Stealth}] (.55,-.48)
 to[bend right=14] node[below,align=center]
 {$g_2\circ g_1(x)=x+d_2-d_1$\\value multiplier $(-1)(-1)=+1$}
 (4.45,-.48);
\end{tikzpicture}
\caption{Triangle functions are signed copies of one root function.
The triangles are placed schematically: each arrow is a map
$x\mapsto\varepsilon x+d$ that carries its entire source triangle
onto its target. The dots mark corresponding points.
Two central reflections compose to a translation, and the two changes
of sign cancel. The dashed arrow shows the composite map.
More generally, two paths to the same triangle must agree: after
removing an integer translation, their difference is a map of the
root triangle onto itself. Among maps $x\mapsto\pm x+d$, only the
identity can do this, and its value multiplier is also $+1$.}
\label{fig:triangle-transport}
\end{figure}

Transfer a zero-triangle constraint to its root. Transfer every canonical
separability relation to its root as well. To justify the latter explicitly,
$g(v+s d_1+t d_2)=g(v)+s\varepsilon d_1+t\varepsilon d_2$.
The function and both boundary traces acquire the same multiplier
$\varepsilon$. Dividing by this multiplier gives the canonical relation
at the image vertex. The recorded edge equations identify those traces
with the retained boundary functions. Thus this transfer is equivalent
in both directions and introduces no new type of relation.
Remove the non-root interiors. Their reconstruction is now fixed.

\paragraph{Compatibility of canonical formulas.}
For each root discard duplicate canonical relations. If two distinct
canonical relations remain, Lemma~\ref{lem:two}, with an affine
permutation of the three vertices, replaces one by zero on their common
edge. This is an equivalence while retaining the other relation.
At most three canonical relations existed, so repetition leaves at most
one. All imposed edge zeros remain in force.

If the root is constrained to zero, impose zero on its three boundary
edges and discard its canonical relations. These vanish identically once
the triangle is zero. The earlier edge equations enforce any required
zeros on external edges and on boundaries of its copies. Retain the
root as a zero triangle.

Otherwise, if a single canonical relation \eqref{eq:sep} remains, replace
it by its third-edge restriction
\begin{equation}\label{eq:third-edge}
c(t)=a(1-t)+b(t),\qquad
c(t)=u(v+(1-t)d_1+t d_2),
\end{equation}
and remove this root's interior. Reconstruct it by \eqref{eq:sep}.
This matches the first two edges since $a(0)=b(0)=0$, and matches the
third edge precisely by \eqref{eq:third-edge}. The reconstruction is
unique, satisfies the retained canonical relation, and therefore also
satisfies every canonical relation removed by an equivalent replacement.
If no canonical relation remains and the root is not constrained to
zero, retain its interior as free. All its boundary equations are still
recorded; there is no other equation involving its interior.

\paragraph{One parameter on every edge.}
Orient each retained edge representative and parameterize it affinely
by $[0,1]$. A signed affine identification between two such edges uses
$t$ or $1-t$. This includes all graph-boundary equations and the
identifications in Lemmas~\ref{lem:canonical} and~\ref{lem:direction}.
A vertex--edge--edge relation has precisely this form by solving its
spatial equation as in \eqref{eq:transport}.

For completeness, consider a relation among three edges of distinct
directions. Their primitive direction vectors have a one-dimensional
linear dependence whose three coefficients have absolute value one:
$d_H-d_V-d_D=0$, where $d_H=e_1$, $d_V=e_2$, and $d_D=e_1-e_2$.
After absorbing the signs and orientations into the parameters,
the spatial equation therefore makes each of the other two parameters
an affine function of the first with slope $+1$ or $-1$. Validity makes
each projection the entire interval $[0,1]$, so these affine maps are
exactly $t$ or $1-t$. The functional equation is consequently a constant
linear combination of trace values at these two parameters.
The same is true of \eqref{eq:third-edge}, and an edge zero is the row
$f_j(t)=0$. Stacking all rows gives $Af(t)+Bf(1-t)=0$.
If no equations remain, use matrices with zero rows; the same kernel
argument still applies.

\paragraph{Reconstruction, gluing, and the refined grid.}
Given admissible reduced data, first reconstruct the separable root
triangles by \eqref{eq:sep}, then their copies by tree transport.
Keep the prescribed functions on free roots and zero roots.
The third-edge equations give agreement on every reconstructed root
boundary, and all graph-boundary equations give agreement on the
boundaries of its copies. Because a coarse edge is a single retained
unknown shared by all incident triangles, the resulting definitions
agree across every common face. They are periodic by construction.
Reversing the equivalences just proved shows that every original face
relation holds. All coarse vertices remain zero.

Each reconstructed triangle function is continuous: it is prescribed
continuous data, zero, a signed affine transport, or a sum of continuous
boundary traces composed with affine coordinates. Agreement on shared
faces and local finiteness of the triangulation give global continuity.
If there are no free roots and every edge trace is zero, all roots and
then all their copies are zero. This proves the nonzero assertion.

Finally a map $x\mapsto\pm x+d$ with $d\in G_q$ preserves $\Pm$.
On a separable triangle the lines $s=j/m$ and $t=j/m$ are parallel to
its sides and pass through vertices of $\Pm$. They are lines of that
triangulation. Thus, when $a$ and $b$ have breakpoints in $m^{-1}\Z$,
$a(s)+b(t)$ is affine on every refined triangle. Reconstruction therefore
preserves piecewise linearity on $\Pm$, as claimed.
\end{proof}

\begin{remark}
The reduction is proved for continuous functions. No interval-lemma
conclusion is asserted for arbitrary discrete data. Discrete data enter
only after reduction; interpolation and the explicit reconstruction
then produce a new continuous piecewise linear solution of all original equations.
\end{remark}

\section{Proof of the finite-witness theorem}\label{sec:visible-proof}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.47\textwidth}
\centering
\begin{tikzpicture}[x=4cm,y=4cm,font=\small]
\fill[traceblue!4] (0,0)--(1,0)--(0,1)--cycle;
\foreach \t in {.333333,.666667}{
 \draw[gray!60,line width=.5pt] (\t,0)--(\t,{1-\t});
 \draw[gray!60,line width=.5pt] (0,\t)--({1-\t},\t);
 \draw[gray!60,line width=.5pt] (\t,0)--(0,\t);
}
\draw[proofedge] (0,0)--(1,0)--(0,1)--cycle;
\foreach \x/\y in {0/0,.333333/0,.666667/0,1/0,0/.333333,0/.666667,0/1,.333333/.666667,.666667/.333333}{
 \draw[fill=white] (\x,\y) circle (1.5pt);
}
\fill[traceblue] (.333333,.333333) circle (2.4pt);
\node[above right,traceblue] at (.333333,.333333) {$1$};
\node[below] at (.5,-.08) {all boundary values $0$};
\node[above] at (.43,1.08) {\textbf{Free interior}};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.51\textwidth}
\centering
\begin{tikzpicture}[x=5cm,y=2.5cm,font=\small]
\node[above] at (.5,1.728) {\textbf{Edge freedom}};
\draw[-{Stealth},gray] (0,0)--(1.07,0);
\draw[-{Stealth},gray] (0,-.08)--(0,1.15);
\draw[traceA] (0,0)--(.333333,.85)--(.666667,.38)--(1,0);
\foreach \x/\y in {0/0,.333333/.85,.666667/.38,1/0}{
 \fill[traceblue] (\x,\y) circle (1.7pt);
}
\draw[guide] (.333333,0)--(.333333,.85);
\draw[guide] (.666667,0)--(.666667,.38);
\node[above,traceblue] at (.333333,.85) {$a$};
\node[above,traceblue] at (.666667,.38) {$b$};
\node[below] at (0,0) {$0$};
\node[below] at (.333333,0) {$1/m$};
\node[below] at (.666667,0) {$1-1/m$};
\node[below] at (1,0) {$1$};
\node[align=center] at (.5,-.48) {$M\binom{a}{b}=0,\quad (a,b)\ne0$};
\end{tikzpicture}
\end{minipage}
\caption{The two ways to construct a perturbation visible on the grid.
Left: for $m=3$, an elementary triangle has an interior grid vertex; assign
it value $1$, all other vertices value $0$, and interpolate to obtain a
tent. Right: place a nonzero kernel vector $(a,b)$ at the two reflected
edge parameters using the reflected tent functions of Lemma~\ref{lem:matrix}. The curve is a
schematic scalar component, with sample positions drawn for $m=3$;
$a,b$ in the proof are vectors. Reconstruction preserves the nonzero
retained nodal values in either case.}
\label{fig:two-perturbations}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:finite-witness}]
Fix $\Sigma$ and write $W=W_\Sigma$. The reverse implication is immediate.
For the forward implication, apply Proposition~\ref{prop:reconstruct}.
Figure~\ref{fig:two-perturbations}
illustrates the two cases.
If there is an unconstrained triangle interior $K$, assign zero to every
retained edge and every other retained triangle. Choose a refined grid
point in $\inte K$. For
$K=v_0+q^{-1}\conv\{0,e_1,e_2\}$ one can use
\[
z=v_0+(mq)^{-1}(e_1+e_2),
\]
which is strictly interior because $m\ge3$; the opposite orientation is
handled by changing the sign. Give $z$ value $1$ and all other refined
vertices of $K$ value $0$, and interpolate on $\Pm|_K$. Make the same
assignment on integer translates. The resulting tent is zero on the
boundary and satisfies every reduced equation. Reconstruction gives the
required $v$, with $v(z)=1$.

If there are no unconstrained interiors, a nonzero element of $W$ gives
a nonzero reduced edge solution. Lemma~\ref{lem:matrix} supplies a
piecewise linear solution $f$ of the reduced system, with zero endpoint
values and a nonzero value at $1/m$ or $1-1/m$. Use its components on the retained edges and
zero on the retained zero triangles. Their boundary values agree because
the relevant edge zero constraints are rows of the reduced system.
Reconstruct by Proposition~\ref{prop:reconstruct}. Some retained edge
has a nonzero value at parameter $1/m$ or $1-1/m$, a point of $G_{mq}$, and
that value is unchanged by reconstruction.
\end{proof}

\FloatBarrier
\section{A finite algorithm}\label{sec:algorithm}

The proof gives an exact decision procedure that uses only values on a
finite group. No explicit construction of the geometric reduction is
needed to run this test.

\begin{corollary}\label{cor:algorithm}
For a continuous piecewise linear minimal valid function $\pi$ over
$\Pq$ with $\mathbf f\in G_q$, extremality and facetness are decided
by the rank of a finite matrix on $H=G_{3q}/\Z^2$.
For rational input vertex values (values in $\Q$, the rational numbers),
the test has bit complexity polynomial
in $q$ and in the bit length of the input.
\end{corollary}
\begin{proof}
Evaluate $\varphi=\pi|_H$ by linear interpolation on the coarse
triangles. There are $N=(3q)^2$ unknown perturbation values $w(x)$.
Construct the finite tight-additivity matrix $C_\pi$ with the normalization rows
$w(0)=w(\mathbf f)=0$ and, for every pair $x,y\in H$ satisfying
\[
\varphi(x)+\varphi(y)=\varphi(x+y),
\]
the row $w(x)+w(y)-w(x+y)=0$. Repeated arguments in a row have their
coefficients added. There are at most $N^2+2$ rows. By
Lemma~\ref{lem:finite}, $\varphi$ is extreme exactly when
$\ker C_\pi=\{0\}$, or equivalently $\operatorname{rank}C_\pi=N$.
Theorem~\ref{thm:main} proves the claim.

For rational input, all values and all tightness comparisons can be
computed exactly with rational arithmetic of polynomial bit length.
The matrix has integer entries of bounded magnitude, so exact rank
computation has polynomial bit complexity in its dimensions. Both
dimensions are polynomial in $q$. This is a bound in the explicit grid
size, not in $\log q$ for a hypothetical succinct encoding.
\end{proof}

If minimality has not been supplied, first check nonnegativity,
normalization, symmetry, and all subadditivity inequalities on
$G_q/\Z^2$. Theorems~\ref{thm:minimal} and~\ref{thm:interpolation}
make this an exact minimality test for the interpolated function.
When the extremality matrix has a nonzero kernel vector, its two small
finite perturbations can be interpolated to obtain distinct minimal
valid functions averaging to $\pi$, as in the proofs of
Lemma~\ref{lem:finite} and Theorem~\ref{thm:interpolation}.
For arbitrary real coefficients the same procedure is an exact-arithmetic
characterization; numerical tolerances do not substitute for exact
identification of tight inequalities.

\FloatBarrier
\appendix

\section{Univariate lifts as introductory examples}\label{sec:examples}
Fix $\mathbf f=(1/2,0)$. Let
\[
\tau(t)=2\operatorname{dist}(t,\Z),\qquad
\pi_E(x_1,x_2)=\tau(x_1),\qquad
\pi_N(x_1,x_2)=\tfrac12\bigl(\tau(x_1)+\tau(3x_1)\bigr).
\]
Both are continuous piecewise linear functions on $\mathcal P_6$ and
are periodic modulo $\Z^2$. They are independent of $x_2$, so their
surfaces are extrusions of one-dimensional profiles. This makes their
geometry easy to see while giving examples for the two-row group problem
itself; see Figure~\ref{fig:minimal-extreme-examples}.

\paragraph{Minimality.}
Distance to $\Z$ is subadditive, and
$\tau(t)+\tau(1/2-t)=1$. Consequently $\tau(x_1)$ is minimal valid by
Theorem~\ref{thm:minimal}. The same is true of $\tau(3x_1)$:
subadditivity is preserved by composition with multiplication by $3$,
and $3/2$ equals $1/2$ modulo $\Z$, so the symmetry condition is
unchanged. Their average $\pi_N$ satisfies all the same minimality
conditions and is also minimal valid.

\paragraph{Minimal but not extreme.}
The displayed expression for $\pi_N$ is a nontrivial average of two
minimal valid functions. They differ, for example, at $x_1=1/6$, where
$\tau(x_1)=1/3$ and $\tau(3x_1)=1$. Thus $\pi_N$ is not extreme.
The dashed curves in Figure~\ref{fig:minimal-extreme-examples} show these
two valid summands. In perturbation notation,
$\pi_N\pm\tfrac12(\tau(x_1)-\tau(3x_1))$ are those summands.

\paragraph{Extreme.}
Here is a direct verification for $\pi_E$. Suppose
$\pi_E=(\rho_1+\rho_2)/2$ with valid summands. As in
Lemma~\ref{lem:finite}, minimality of the average makes both summands
minimal. Nonnegativity and $\pi_E(0,y)=0$ imply $\rho_i(0,y)=0$
for all $y$. Subadditivity using both $(0,y)$ and $(0,-y)$ then gives
$\rho_i(x,y)=\rho_i(x,0)$.
Every pair $s,t\ge0$ with $s+t\le1/2$ is additive for $\pi_E$ along
the first coordinate. The nonnegative subadditivity slacks of the two
summands average to zero there, so both summands inherit these
additivities. Their bounded one-dimensional restrictions therefore
satisfy $\rho_i(t,0)=c_it$ on $[0,1/2]$.
Normalization gives $\rho_i(1/2,0)=1$, hence $c_i=2$.
Apply the same additive argument on the negative half-interval
$[-1/2,0]$. Since $\rho_i(-1/2,0)=1$ by periodicity, it gives
$\rho_i(-t,0)=2t$ for $0\le t\le1/2$.
Periodicity now proves $\rho_i=\pi_E$ everywhere. Thus $\pi_E$ is extreme.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.48\textwidth}
\centering
\textbf{Extreme: $\pi_E$}\par\smallskip
\begin{tikzpicture}
\begin{axis}[width=\linewidth,height=5.3cm,view={35}{25},
 xmin=0,xmax=1,ymin=0,ymax=1,zmin=0,zmax=1,
 xlabel={$x_1$},ylabel={$x_2$},zlabel={value},
 xtick={0,.5,1},ytick={0,.5,1},ztick={0,.5,1},
 tick label style={font=\scriptsize},label style={font=\small},
 colormap={blueproof}{color(0cm)=(traceblue!12);color(1cm)=(traceblue)},
 grid=major]
\addplot3[surf,shader=flat,draw=traceblue!60,mesh/cols=7] coordinates {
(0.00000000,0.00,0.00000000) (0.16666667,0.00,0.33333333) (0.33333333,0.00,0.66666667) (0.50000000,0.00,1.00000000) (0.66666667,0.00,0.66666667) (0.83333333,0.00,0.33333333) (1.00000000,0.00,0.00000000)
(0.00000000,0.25,0.00000000) (0.16666667,0.25,0.33333333) (0.33333333,0.25,0.66666667) (0.50000000,0.25,1.00000000) (0.66666667,0.25,0.66666667) (0.83333333,0.25,0.33333333) (1.00000000,0.25,0.00000000)
(0.00000000,0.50,0.00000000) (0.16666667,0.50,0.33333333) (0.33333333,0.50,0.66666667) (0.50000000,0.50,1.00000000) (0.66666667,0.50,0.66666667) (0.83333333,0.50,0.33333333) (1.00000000,0.50,0.00000000)
(0.00000000,0.75,0.00000000) (0.16666667,0.75,0.33333333) (0.33333333,0.75,0.66666667) (0.50000000,0.75,1.00000000) (0.66666667,0.75,0.66666667) (0.83333333,0.75,0.33333333) (1.00000000,0.75,0.00000000)
(0.00000000,1.00,0.00000000) (0.16666667,1.00,0.33333333) (0.33333333,1.00,0.66666667) (0.50000000,1.00,1.00000000) (0.66666667,1.00,0.66666667) (0.83333333,1.00,0.33333333) (1.00000000,1.00,0.00000000)
};
\end{axis}
\end{tikzpicture}

\begin{tikzpicture}
\begin{axis}[width=\linewidth,height=4.2cm,
 xmin=0,xmax=1,ymin=0,ymax=1.08,
 xlabel={$x_1$},ylabel={value},xtick={0,.5,1},ytick={0,.5,1},
 tick label style={font=\scriptsize},label style={font=\small},grid=major]
\addplot[traceblue,very thick] coordinates {(0,0)(.5,1)(1,0)};
\end{axis}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.48\textwidth}
\centering
\textbf{Minimal, not extreme: $\pi_N$}\par\smallskip
\begin{tikzpicture}
\begin{axis}[width=\linewidth,height=5.3cm,view={35}{25},
 xmin=0,xmax=1,ymin=0,ymax=1,zmin=0,zmax=1,
 xlabel={$x_1$},ylabel={$x_2$},zlabel={value},
 xtick={0,.5,1},ytick={0,.5,1},ztick={0,.5,1},
 tick label style={font=\scriptsize},label style={font=\small},
 colormap={orangeproof}{color(0cm)=(traceorange!12);color(1cm)=(traceorange)},
 grid=major]
\addplot3[surf,shader=flat,draw=traceorange!60,mesh/cols=7] coordinates {
(0.00000000,0.00,0.00000000) (0.16666667,0.00,0.66666667) (0.33333333,0.00,0.33333333) (0.50000000,0.00,1.00000000) (0.66666667,0.00,0.33333333) (0.83333333,0.00,0.66666667) (1.00000000,0.00,0.00000000)
(0.00000000,0.25,0.00000000) (0.16666667,0.25,0.66666667) (0.33333333,0.25,0.33333333) (0.50000000,0.25,1.00000000) (0.66666667,0.25,0.33333333) (0.83333333,0.25,0.66666667) (1.00000000,0.25,0.00000000)
(0.00000000,0.50,0.00000000) (0.16666667,0.50,0.66666667) (0.33333333,0.50,0.33333333) (0.50000000,0.50,1.00000000) (0.66666667,0.50,0.33333333) (0.83333333,0.50,0.66666667) (1.00000000,0.50,0.00000000)
(0.00000000,0.75,0.00000000) (0.16666667,0.75,0.66666667) (0.33333333,0.75,0.33333333) (0.50000000,0.75,1.00000000) (0.66666667,0.75,0.33333333) (0.83333333,0.75,0.66666667) (1.00000000,0.75,0.00000000)
(0.00000000,1.00,0.00000000) (0.16666667,1.00,0.66666667) (0.33333333,1.00,0.33333333) (0.50000000,1.00,1.00000000) (0.66666667,1.00,0.33333333) (0.83333333,1.00,0.66666667) (1.00000000,1.00,0.00000000)
};
\end{axis}
\end{tikzpicture}

\begin{tikzpicture}
\begin{axis}[width=\linewidth,height=4.2cm,
 xmin=0,xmax=1,ymin=0,ymax=1.08,
 xlabel={$x_1$},ylabel={value},xtick={0,.5,1},ytick={0,.5,1},
 tick label style={font=\scriptsize},label style={font=\small},grid=major,
 legend style={at={(.5,-.30)},anchor=north,font=\scriptsize,draw=none},
 legend columns=3]
\addplot[traceblue,densely dashed,thick] coordinates {(0,0)(.5,1)(1,0)};
\addlegendentry{$\tau(x_1)$}
\addplot[gray,dashdotted,thick] coordinates
 {(0,0)(.16666667,1)(.33333333,0)(.5,1)(.66666667,0)(.83333333,1)(1,0)};
\addlegendentry{$\tau(3x_1)$}
\addplot[traceorange,very thick] coordinates
 {(0,0)(.16666667,.66666667)(.33333333,.33333333)(.5,1)
  (.66666667,.33333333)(.83333333,.66666667)(1,0)};
\addlegendentry{$\pi_N$}
\end{axis}
\end{tikzpicture}
\end{minipage}
\caption{Two minimal valid functions for $\mathbf f=(1/2,0)$, shown on
$[0,1]^2$ (top) and in the cross-section $x_2=0$ (bottom), with matching
scales. The blue tent function is extreme. The orange function is
minimal but not extreme: it is the pointwise average of the two distinct
minimal valid profiles drawn with dashed and dash-dotted lines.
The surfaces extend periodically in both coordinates.}
\label{fig:minimal-extreme-examples}
\end{figure}
\FloatBarrier

\section{Overlapping separability on a convex domain}
The following form of the hidden interval lemma isolates the interaction
between two additive descriptions of the same two-dimensional domain.
Its proof does not require that domain to be a triangle.

\begin{lemma}[Overlapping separability]\label{lem:overlap-general}
Let $D\subseteq\R^2$ be compact, convex, and full dimensional, and let
$\alpha\ne0$. Suppose continuous univariate profiles satisfy
\[
H(s,t)=a(s)+b(t)=c(s+\alpha t)+d(t)\qquad((s,t)\in D).
\]
Then $a$ and $c$ are affine with the same slope on their respective
projected intervals. Consequently there is a constant $\gamma$ such that
\[
H(s_2,t)-H(s_1,t)=\gamma(s_2-s_1)
\quad\text{whenever }(s_1,t),(s_2,t)\in D.
\]
\end{lemma}
\begin{proof}
Set $r=\alpha t$ and $B(r)=b(r/\alpha)-d(r/\alpha)$.
The two descriptions give
\[
a(s)+B(r)=c(s+r)
\]
on the full-dimensional convex domain
$\{(s,\alpha t):(s,t)\in D\}$.
The one-dimensional case of Theorem~\ref{thm:interval}(1) makes
$a,B,c$ affine with a common slope on the three projected intervals.
Profiles defined only on these compact intervals may first be extended
continuously to $\R$; their values outside the intervals are immaterial.
The conclusion about $H$ follows from $H(s,t)=a(s)+b(t)$.
\end{proof}

To relate the statement to geometric additivity, suppose a common convex
set $K$ has two representations
\[
x=p+s d+t e=\widetilde p+\widetilde s d+\widetilde t\,\widetilde e,
\]
where each of $(d,e)$, $(d,\widetilde e)$, and $(e,\widetilde e)$ is
linearly independent. The change of coordinates has the form
\[
\widetilde s=\eta+s+\alpha t,\qquad
\widetilde t=\zeta+\beta t,\qquad \alpha\beta\ne0.
\]
Two separability formulas for a continuous function on $K$ therefore
have exactly the form of Lemma~\ref{lem:overlap-general}, after absorbing
$\eta,\zeta,\beta$ into the profiles. Its conclusion says the two
profiles along the common direction $d$ have the same affine slope,
and the function on $K$ is affine along that direction. This includes
the setting where the formulas arise from two additive domains with
equal two-dimensional sum projection and translated first-argument
segments. For the main theorem, Lemma~\ref{lem:two} gives a shorter direct proof
because the vertex values vanish.

\section*{Formal verification and use of artificial intelligence}
The \href{https://github.com/RobertHildebrand/AI-papers/tree/331cfb23ffa5095d4e98bd17b7aa852e1440fe3b/equivariant-perturbation-iv/verification/lean}{Lean project}
and its \href{https://github.com/RobertHildebrand/AI-papers/blob/331cfb23ffa5095d4e98bd17b7aa852e1440fe3b/equivariant-perturbation-iv/lean-verification-companion.pdf}{verification companion}
describe the scope of the formal proofs.
The finite-witness theorem (Theorem~\ref{thm:finite-witness}) uses the
convex-domain interval lemma as a hypothesis.
For Theorem~\ref{thm:main}, the proof of \texttt{manuscript\_main} also
assumes minimal-profile interpolation on the standard triangulation,
a finite presentation of additive faces, and the necessity direction of the
Gomory--Johnson minimality characterization.
The supplement combines all proof modules in one Lean file.
From \texttt{anc/}, run \texttt{lake exe cache get} followed by
\texttt{lake env lean -s 65536 Equivariant.lean} to replay the proofs
and the axiom audit.

AI wrote this alternative exposition. OpenAI Codex prepared this version
and reran the Lean checks. No part of this alternative proof is claimed
to have been checked and understood by a human.

\section*{Acknowledgments}
The authors gratefully acknowledge partial support from the National
Science Foundation through grants DMS-0914873 (R.~Hildebrand,
M.~K\"oppe), DMS-1320051 (M.~K\"oppe), and DMS-2012764
(M.~K\"oppe, L.~Xu). R.~Hildebrand was also supported by ONR grant
N00014-20-1-2156. Any opinions, findings, conclusions, or recommendations
expressed here are those of the authors and do not necessarily reflect
the views of the Office of Naval Research.

\end{document}